\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Integral Tate classes and quadratic covers}}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>104 D\@Alph{\numexpr\value{introtheorem}-104\relax}\else\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\OAI}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{OpenAI Math Release}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\makeatletter
\let\MSauthors\@setauthors
\def\@setauthors{\MSauthors\par\vspace{2pt}\centerline{\normalfont\small\scshape Research Manuscript}\par\nobreak\vspace{2pt}
\centerline{\normalfont\small\href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}}}
\makeatother
\title[Integral Tate classes and quadratic covers]{Integral Tate classes on supersingular abelian varieties via Artin--Schreier covers}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}

\address{Independent Researcher, Medellín, Colombia}
\date{December 31, 2026}

\begin{document}
\begin{abstract}
We study integral cycle maps over finite fields. Quadratic Artin--Schreier covers supply primitive classes at two, including two monomials on the fourth power of a supersingular elliptic curve. Combining this construction with odd-prime descent gives surjectivity at every invertible prime on every power of an isotypic supersingular abelian variety and on products of supersingular elliptic curves. We also treat Fermat products, one-cycles and a multiplier for products involving ordinary elliptic curves.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}\label{s:intro}
Passing to a finite extension can turn an invariant into a product of divisor classes. Returning by trace may multiply the desired class by the coefficient prime. We track that multiplier at the level of an integral basis. The distinction matters even in codimension two on a fourth power.

Throughout the finite-field arguments $p$ denotes the characteristic and the coefficient prime $\ell$ differs from $p$. Unless the arithmetic target is explicitly indicated we take Galois invariants of geometric cohomology with its Tate twist. The divisor and homomorphism inputs come from Tate \cite{fer21:tate}.

Write $\bar X=X\times_k\bar k$ for base change to an algebraic
closure and $\mathrm{CH}^c$ for cycles of codimension $c$ modulo
rational equivalence. Transfer along a finite extension is proper
pushforward along the projection. Dividing this transfer by the
extension degree is legitimate over $\Z_\ell$ when that degree is a
unit. This restriction matters in passing from a split product to a
form. In particular the quadratic construction with dyadic
coefficients takes place in odd characteristic.

In statements about finite fields let $k$ denote the base field,
$q=|k|$, and $k_j$ its extension of degree $j$. We write $F$
for geometric Frobenius, $\operatorname{ord}_m(a)$ for the
multiplicative order of a unit modulo $m$, and $v_\ell$ for
the valuation with $v_\ell(\ell)=1$. A geometric invariant is a class fixed by the Galois group of the indicated
field. Realizing such a class means producing a cycle over that
field with coefficients in $\mathbb Z_\ell$. By contrast, the
arithmetic target is the cohomology of $X$ itself, before any
base change. For comparisons below the distinction matters even
when the edge map between the two targets is surjective.

\subsection{Main results}
The examples range from diagonal products to Jacobians of covers. We begin with degrees that are units at the coefficient prime and then isolate the corrections needed at the remaining primes.

\begin{introtheorem}[Diagonal products over a finite field]\label{fer21:main}
Let $k$ be finite of characteristic $p$. Let $X$ be a finite
product of positive-dimensional hypersurfaces
$\sum_{i=0}^{n+1} b_i x_i^m=0$ with $b_i\in k^\times$ and
$m$ a power of an odd prime different from $p$. The dimensions,
degrees and underlying primes may vary independently.
For each prime $\ell$ not dividing $p$ or any degree, the maps
\[
 \mathrm{CH}^c(X)\otimes\Z_\ell\longrightarrow
 H^{2c}(\bar X,\Z_\ell(c))^{\operatorname{Gal}(\bar k/k)}
\]
are surjective for all $c$.
\prooflink{fer21:sec}
\end{introtheorem}

The field of definition is more delicate for Jacobians. An exterior
monomial can be fixed while its individual entries are permuted.
We treat this by taking products of conjugate cycles, keeping the
sign with which Frobenius acts on an exterior power.

\begin{introtheorem}[Exterior powers over the ground field]\label{nr22:main}
In Theorem~\ref{fer21:main} replace any number of curve factors
by their Jacobians. For each underlying prime $r$ with
$\operatorname{ord}_r(p)$ even, put
$a_r=v_\ell(\operatorname{ord}_r(|k|))$. The integral surjectivity
holds in every codimension over $k$ and every finite extension if
$\ell=2$ or if all the $a_r$ in this list are equal. This includes
an empty list, a single prime and arbitrary powers of any one
Jacobian in the theorem. Without that condition, the cokernel
is killed by $\ell^{\max(\{0\}\cup\{a_r\})}$. A test on individual
monomials gives a finer exponent and an exact minimum for
equivariant choices of pairs.
\prooflink{nr22:sec}
\end{introtheorem}

The unequal orbit lengths in Example~\ref{nr22:mixed} preclude
a stable matching. A quotient abelian variety can instead
realize the determinant of all the entries together. The local
condition for this argument involves the order of the
characteristic modulo the coefficient prime.

\begin{introtheorem}[Integral classes from determinants]\label{obs23:main}
Let $\ell\ne p$ be an odd prime such that
$\operatorname{ord}_\ell(p)$ is even. In the setting of
Theorem~\ref{nr22:main}, with $\ell$ prime to all the degrees,
the integral cycle map onto the geometric invariants is surjective
in every codimension over every finite extension, without a
condition on the numbers $a_r$. This includes the class itself
in Example~\ref{nr22:mixed} over $\mathbb F_{16}$ at $\ell=3$.
\prooflink{obs23:sec}
\end{introtheorem}

The loss for unequal odd orbit lengths can be avoided by
a cycle that involves more than two entries at a time.
We construct it with two complementary linear spaces on a
Hermitian hypersurface. Their intersection detects a unit in
the integral quotient by cyclic transfers.

\begin{introtheorem}[Integral descent for mixed Jacobians]\label{cycles23:main}
In Theorem~\ref{fer21:main}, allow also the additional factors
of Corollary~\ref{fer22:herm}. Any collection of curve factors
may be replaced by their Jacobians. For every permitted $\ell$
the cycle map to the Galois invariants in geometric cohomology
is surjective in all codimensions over the given finite field
and over each finite extension. In particular the class of
Example~\ref{nr22:mixed} itself is algebraic with its indicated
coefficients. The matching minimum of Theorem~\ref{nr22:cost}
still holds for the prescribed choices of pairs.
\prooflink{cycles23:sec}
\end{introtheorem}

We next allow a first cohomology lattice which does not admit
a basis permuted up to scalars. The obstruction is accounted
for by a change of symmetry in a category of integral
representations. This also measures the number of classes
missed by a construction from divisors and transfers.

\begin{introtheorem}[An arbitrary lattice of prime cyclic order]\label{st23:main}
Let $A$ be supersingular over a finite field $k$ of characteristic
$p$, let $\ell$ be an odd prime different from $p$, and put
$q=|k|$. Suppose the orders of the roots of unity
$\alpha/\sqrt q$ for the Frobenius eigenvalues $\alpha$ on
first cohomology are such that
none is divisible by $\ell^2$. For all $n\ge1$, all finite
extensions $L/k$ and all $c\ge0$,
\[
 \mathrm{CH}^c(A_L^n)\otimes\Z_\ell
 \longrightarrow H^{2c}(\bar A^n,\Z_\ell(c))^{\operatorname{Gal}(\bar k/L)}
 \quad\text{is surjective}.
\]
This applies in particular when $2\dim A<\ell(\ell-1)$.
In the product of Example~\ref{nr22:mixed}, the quotient of
the invariant lattice in codimension two by products of
invariant divisors and transfers from the cubic extension
has dimension $528$ over $\mathbb F_3$.
\prooflink{st23:sec}
\end{introtheorem}

At the prime two the intersection used for the odd primes
is even. A different construction uses abelian surfaces
and a decomposition of the integral lattice which also
works over fields of nonsquare cardinality.

\begin{introtheorem}[The coefficient prime two]\label{arb24:main}
Let $A$ be supersingular over a finite field $k$ of odd
cardinality $q$. Suppose no normalized eigenvalue
$\alpha/\sqrt q$ of Frobenius on $H^1$ has order divisible
by four. For all $n\ge1$, finite extensions $L/k$ and $d\ge0$,
\[
 \mathrm{CH}^d(A_L^n)\otimes\Z_2 \longrightarrow
 H^{2d}(\bar A^n,\Z_2(d))^{\operatorname{Gal}(\bar k/L)}
 \quad\text{is surjective}.
\]
If geometric Frobenius $F$ already satisfies $F^2=q$ on $H^1$ over $k$, the invariants in all
even degrees with their Tate twists are generated as an algebra
by transfers from the quadratic extension, divisors and
codimension-two classes. There is a supersingular surface
over $\mathbb F_5$ for which the quotient in codimension two
on its $n$th power by products of invariant divisors and
quadratic transfers has dimension $\binom n2+n^3$ over
$\mathbb F_2$.
\prooflink{arb24:sec}
\end{introtheorem}

The distinction between geometric and ground-field cycles also
affects factorizations through Jacobians. Call an abelian variety
isotypic over a field if over that field it is isogenous to a
power of a simple abelian variety.

In this statement a factorization of multiplication by $m$
means that the two maps of abelian varieties are defined
over the indicated field and their composite is $[m]$ on the
given abelian variety. The letter $p$ refers to the characteristic
even when the multiplier has been obtained by varying $\ell$.

\begin{introtheorem}[Jacobians over the given finite field]\label{arb24jac:main}
Let $A/k$ be an isotypic supersingular abelian variety of
dimension $g>0$ over a finite field of characteristic $p$.
On every power over every finite extension, integral Tate
surjectivity onto geometric invariants holds for one-cycles
at every prime $\ell\ne p$, and in all codimensions for
every odd $\ell\ne p$. For $L/k$ finite, multiplication by
$p^{v_p((2g-1)!)}$ on $A_L$ factors over $L$ through a
product of Jacobians of smooth projective geometrically
integral curves with an $L$-point. In particular $A_L$ is a
direct summand of such a product if $p>2g-1$. In the
principally polarized case $(g-1)!$ suffices in place of
$(2g-1)!$ in the exponent.
\prooflink{arb24jac:sec}
\end{introtheorem}

The remaining common order at two leads to a test on a
single product of elliptic curves. For a variety $X$ over
a finite field $k$ of odd characteristic write
\[
 D^c_2(X/k)=\operatorname{coker}\left(
 \mathrm{CH}^c(X)\otimes\Z_2\longrightarrow
 H^{2c}(\bar X,\Z_2(c))^{\operatorname{Gal}(\bar k/k)}
 \right).
\]

\begin{introtheorem}[One elliptic fourth power at two]\label{dyad25:main}
Fix a prime $p\equiv3\pmod4$ and put
$E/\mathbb F_p:\ y^2=x^3-x$. The following are equivalent.
\begin{enumerate}
\item $D^2_2(E^4/\mathbb F_p)=0$.
\item For every isotypic supersingular abelian variety over
any finite field of characteristic $p$, the map in
Theorem~\ref{arb24:main} is surjective on all powers over
all finite extensions, in every codimension.
\item The unramified cohomology group
$H^3_{\rm nr}(\mathbb F_p(E^4)/\mathbb F_p,\Q_2/\Z_2(2))$
vanishes.
\end{enumerate}
The group in the first test is killed by two and has
dimension at most two over $\mathbb F_2$. In the test
one only needs to decide whether two specified coefficients
can be made units, and one coefficient suffices if
$p\equiv3\pmod8$. Theorem~\ref{dyad26:main} below settles the test.
For $p\equiv1\pmod4$ the second assertion holds without
a test. For every coefficient prime different from the
characteristic, the arithmetic and geometric invariant
cycle cokernels agree on every supersingular abelian
variety over a finite field. For a product of supersingular
elliptic curves over a field of square cardinality both
cokernels vanish in every codimension on all powers and
over all finite extensions at every such prime.
\prooflink{dyad25:sec}
\end{introtheorem}

We can remove the exceptional primes in a family with arbitrary
integral lattices inside each isogeny class. In the following
statement, an isogeny over the given field need not have degree
prime to the coefficient prime.

\begin{introtheorem}[Products in ordinary elliptic isogeny classes]\label{pair25:main}
Let $A=\prod_{j=1}^s A_j$ over $k$, where $A_j$ is $k$-isogenous
to a power of an ordinary elliptic curve $E_j/k$ and the quadratic
fields generated by their Frobenius roots are distinct. On every
power of $A$, over every finite extension and at every $\ell\ne p$,
all invariant integral classes in twisted even geometric cohomology
are $\Z_\ell$-linear combinations of products of divisors over
the given field. For complex abelian varieties $A_j$ isogenous
to powers of CM elliptic curves with distinct multiplication
fields, every integral Hodge class on every power of the product
is an integral combination of products of divisors.
\prooflink{pair25:sec}
\end{introtheorem}

We can now settle the test in Theorem~\ref{dyad25:main}.
The extra cycles come from linear spaces in quadratic
Artin--Schreier covers, followed by divisor correspondences
on products of curves. This construction also handles
mixed orders at two when the integral lattice is a sum of
cyclic blocks.

\begin{introtheorem}[Quadratic covers and the fourth-power test]\label{dyad26:main}
For every $p\equiv3\pmod4$ and $E/\mathbb F_p$ given by
$y^2=x^3-x$,
\[
             D^2_2(E^4/\mathbb F_p)=0 .
\]
For a product of isotypic supersingular abelian varieties
over a finite field of odd characteristic, the integral
cycle maps at two, both to geometric invariants and to
arithmetic cohomology, are surjective in every codimension
on every power over every finite extension. In particular
the same conclusion holds at every invertible coefficient
prime for each isotypic supersingular abelian variety
and for arbitrary products of supersingular elliptic curves
over a finite field, including characteristic two.
\prooflink{dyad26:sec}
\end{introtheorem}

\section{Proof strategy and dependencies}\label{s:dep}

Each row gives a route to a main result. The left column names the input, the middle column records the operation, and the shaded boxes link to the corresponding statements. The hypotheses of each row are those of the linked result.
\begin{center}
\begin{tikzpicture}[box/.style={rectangle,draw,rounded corners=2pt,align=center,minimum height=8mm,text width=41mm,font=\small},link/.style={-Stealth,thin}]
\node[box,draw=citeblue,dashed] (a0) at (0,-0.0){Fermat eigenspaces};
\node[box] (b0) at (5.15,-0.0){Integral orbit sums};
\node[box,thick,text width=28mm,fill=black!6] (c0) at (9.7,-0.0){Theorem~\ref{fer21:main}};
\draw[link] (a0) -- (b0);\draw[link] (b0) -- (c0);
\node[box,draw=citeblue,dashed] (a1) at (0,-1.15){Hermitian planes};
\node[box] (b1) at (5.15,-1.15){Unequal pairs};
\node[box,thick,text width=28mm,fill=black!6] (c1) at (9.7,-1.15){Theorem~\ref{cycles23:main}};
\draw[link] (a1) -- (b1);\draw[link] (b1) -- (c1);
\node[box,draw=citeblue,dashed] (a2) at (0,-2.3){Cyclic lattices};
\node[box] (b2) at (5.15,-2.3){Residual generators};
\node[box,thick,text width=28mm,fill=black!6] (c2) at (9.7,-2.3){Theorem~\ref{st23:main}};
\draw[link] (a2) -- (b2);\draw[link] (b2) -- (c2);
\node[box,draw=citeblue,dashed] (a3) at (0,-3.4499999999999997){Quadratic covers};
\node[box] (b3) at (5.15,-3.4499999999999997){Primitive monomials};
\node[box,thick,text width=28mm,fill=black!6] (c3) at (9.7,-3.4499999999999997){Theorem~\ref{dyad26:main}};
\draw[link] (a3) -- (b3);\draw[link] (b3) -- (c3);
\end{tikzpicture}
\end{center}
\section{Integral classes on products of Fermat varieties}\label{fer21:sec}
We seek cycles over the given finite field, with integral coefficients
at a prime $\ell$ away from the characteristic and the degrees.
The target consists of invariants in geometric cohomology. This
distinction matters when the degree of a splitting field is divisible
by $\ell$.

Shioda \cite[Theorem~4]{fer21:sh} gives an inductive criterion
for rational Tate. Sugiyama \cite[Theorem~1.1]{fer22:sug}
treats products of diagonal hypersurfaces under arithmetic
conditions on the degrees and residue orders. Milne
\cite[Theorem~3.1]{fer22:mil} reports full Tate for abelian
varieties over finite fields. Rational generation alone leaves the
index of the cycle lattice undetermined. Suwa
\cite[Proposition~5.8]{fer21:su} studies ordinary discriminants.
The integral theorem of \cite{Series01} includes primes dividing
the degrees for products of Fermat threefolds in its squarefree
supersingular range. Chen \cite[Theorem~1.1]{fer22:chen}
announces integral surjectivity for one-cycles with an arithmetic
target. Our argument in all codimensions uses the Jacobi sums of
\cite{fer21:sk}, Aoki's cycles \cite{fer22:aoki}, the norm and
join calculations of Amichis Luengo \cite{fer21:al}, and Tate's
homomorphism theorem. We give the integral calculations here to
track fields of definition.

\subsection{Primitive cycles and their fields}
We use the notation $X_m^n(\mathbf b)$ for the hypersurface
$\sum_{i=0}^{n+1} b_i x_i^m=0$
and $X_m^n$ for the case $b_i=1$. For the moment we work with
$X_m^n$. Fix a common multiple $M$ of the degrees, prime to the
characteristic and to $\ell$, and work over
$W=\Z_\ell[\zeta_M]$ inside $\overline{\Q}_\ell$.
This unramified discrete valuation ring is finite free and
faithfully flat over $\Z_\ell$. Choose compatible geometric roots
of unity for the diagonal automorphisms. Their group is
$\mu_m^{n+2}/\mu_m$, with the denominator embedded diagonally.
Use pullback for its action and write $e_\alpha$ for the
character projector, obtained by averaging against the inverse
character over this group. The only denominators are powers of
$m$. These are algebraic correspondences over a field containing
$\mu_m$. Galois acts on the geometric transformations with
the auxiliary coefficients in $W$ held fixed.
The primitive middle cohomology has rank-one free summands
with labels
\[
             \alpha=(a_0,\ldots,a_{n+1}),\qquad
             0\ne a_j\in\Z/m,\quad \sum_j a_j=0.
\]
The decomposition over characteristic zero coefficients is the
classical one \cite[\S3]{fer21:sk}. Over $\C$ the corresponding
residues have monomials of exponents $\langle a_j\rangle-1$
in the Jacobian ring, with $\langle a_j\rangle$ in
$\{1,\ldots,m-1\}$. Each occurs once since the ring kills
each variable to power $m-1$. Smooth proper base change gives
the same ranks and pairings, with torsion freeness by integral
weak Lefschetz and duality. The ambient parts are split by
hyperplane powers and their duals divided by $m$. Opposite
labels pair perfectly by equivariance. In dimension zero take
the augmentation summand of the $m$ points. A generator below
always means an integral basis of the free line over $W$.

\begin{lem}[Paired letters]\label{fer21:join}
Suppose all entries in a list of labels of one odd degree $m$
can be grouped into opposite pairs across the whole list. The
tensor of the labeled lines, twisted by half the total dimension,
has an algebraic generator over a field containing $\mu_m$,
in characteristic zero or prime to $m\ell$.
\end{lem}
\begin{proof}
A pair $(a,-a)$ is a label on $X_m^0$. Project one rational
point to this character. The points form a regular orbit and
$m$ is a unit. Oddness supplies roots of $-1$ in the same field.

We include the integral argument of Amichis Luengo
\cite[Theorem~3, \S9]{fer21:al} for the join, allowing also
zero-dimensional factors. Given two blocks of dimensions
$u,v\ge0$, the correspondence to $X_m^{u+v+2}$ sends two points
to the joining line in the disjoint coordinate subspaces.
On primitive lines equivariance concatenates the labels and
the correspondence shifts degree by two with one Tate twist.
Write $\Gamma=i_*\pi^*$ for the map from the product via the
bundle $\pi$ of joining lines to the target by $i$.

Blow up the target along the two disjoint coordinate
hypersurfaces. The strict transform of the join is the
projective bundle of the two tautological lines. In the
blow-up chart at either center the new direction is precisely
the point of the other hypersurface, also for zero-dimensional
centers. Exceptional cohomology has trivial action in one
block, hence zero projection on a character nontrivial in both.
The strict transform has class $m$ times the pulled back
hyperplane minus $m$ times each exceptional divisor, since the
local equation at a center is the degree-$m$ polynomial in
the other coordinates. Its degree on a ruling is $m-m-m=-m$.
Self-intersection and integration on the ruling therefore give
$\Gamma^t\Gamma=-m$ on the indicated summand. The two free
lines are identified with inverse $-m^{-1}\Gamma^t$.
Starting with the pairs, concatenate, permute coordinates, and
split into the desired blocks.
\end{proof}

Before passing to the orbit calculation we need to realize
the relations involving a nonunit letter. The following form
of the norm calculation specifies one small extension on which
each projected cycle is available.

\begin{lem}[Aoki's cycles with a specified field]\label{fer22:atom}
Suppose $m=rd$ is a power of an odd prime $r$ and $d>1$.
Set $h=(r-1)/2$. Over any finite field of characteristic prime
to $m\ell$ containing $\mu_m$ and a solution $\gamma^d=-r$,
each primitive line in $H^{2h}(\overline{X_m^{2h}},W(h))$
with label
\[
 A_x=(x,x+d,\ldots,x+(r-1)d,-rx),\qquad 1\le x<d,
\]
has an algebraic generator. The same holds in characteristic
zero and after permutations of coordinates.
\end{lem}
\begin{proof}
We give the prime-power calculation of
\cite[Proposition~4.1]{fer21:al} using the complete intersection
of \cite[Theorem~2-1]{fer22:aoki}. First work in characteristic
zero. Write the coordinates as $x_1,\ldots,x_r,z$, let
$y_i=x_i^d$, $B=\prod_i x_i$ and let $E_j$ be the elementary
symmetric functions. Use the cycle $Y_d$ cut out by
\[
 E_1(y)=\cdots=E_h(y)=0,\qquad z^r=\gamma B .
\]
Newton's identities give vanishing of the first $h$ power
sums of $y$ and $\sum y_i^r=rE_r(y)$, since all intermediate
terms contain one of those power sums or an $E_j$ with $j\le h$.
Thus the equations imply the Fermat equation. The map from the
affine $x$-space to all $r$ elementary symmetric functions of $y$
is finite surjective, and the last equation is monic in $z$.
This proves the expected codimension $h+1$ in projective space.
These equations form a regular sequence. Locally along $Y_d$ the
Fermat equation can replace one of its members, since its
differential is nonzero. Hence the embedding in $X_m^{2h}$ is
regular as well.

Write $H$ for the hyperplane class and $D=\deg Y_d=h!\,r d^h$.
The normal bundle has total Chern class
\[
 c(N_{Y_d/X_m^{2h}})=
       (1+rH)\prod_{j=1}^h(1+jdH)/(1+rdH).
\]
For $C_j=[t^j]\prod_{i=1}^h(1+it)/(1+rt)$, evaluation of
the numerator at $-1/r$ yields
$C_h=(-1)^h(r-1)!/h!$, and $rC_{h-1}=h!-C_h$.
Self-intersection, followed by subtraction of the ambient
part, gives
\[
  Y_d^2-D^2/m
  =D(d^h C_h+r d^{h-1} C_{h-1})-D^2/m
  =(-1)^h r!(d-1)d^{r-2}.
\]

For a primitive character $a$ put
$c_a(d)=\langle e_a[Y_d],e_{-a}[Y_d]\rangle$.
The diagonal transformation with exponents $r,-r$ in any
two of the first $r$ positions and zero elsewhere fixes $Y_d$.
So does the transformation with exponents $r,1$ in any one
of these positions and the last. A nonzero component thus
requires the first entries to agree modulo $d$ and the last
to equal $-r$ times the common residue. Repetition among the
first $r$ entries kills the component. Indeed a transposition
of equal entries fixes the cycle and acts by $-1$ on the
residue line by the sign of the volume form. The lattice is
torsion free even at $\ell=2$. This leaves only permutations
of the first $r$ entries of $A_x$.

The numbers $c_a(d)$ agree on each level $s=\gcd(x,d)$.
Permutations preserve $Y_d$, and arithmetic Galois acting on
the geometric diagonal transformations permutes the labels by
all units modulo $m$. Here we compute over $\overline{\Q}$
with coefficients in $W$ held fixed. A conjugate of $\gamma$
differs by a $d$th root of unity, so a conjugate of $Y_d$
is a translate by scaling $z$ by an $m$th root of unity.
The two character factors of this translation cancel in the
pairing. Units act transitively on the residues of each level,
which has $r!\,\varphi(d/s)$ labels.

For $s>1$ put $d'=d/s$ and choose $\gamma'=\gamma^s$.
The coordinate $s$-power map to $X_{rd'}^{2h}$ has degree
$s^r$. Its pullback of $Y_{d'}$ is the sum of $s$ translates
of $Y_d$, by factoring $z^{rs}-(\gamma B)^s$ on the first
$h$ equations. This is an equality of cycles by addition of
Cartier divisors, as all factors are monic in $z$.
The translations scale $z$ by $\zeta_m^{jd'}$ for $0\le j<s$,
on which $a$ is trivial because $s\mid x$. Equivariance of
pullback multiplies labels by $s$. Consequently
\[
       s^2 c_a(d)=s^r c_{a/s}(d').
\]
Sum over all labels, using the primitive self-intersection
above and $\sum_{s\mid d,\,s<d}\varphi(d/s)=d-1$.
Induction on $d$ gives $c_a(d)=(-1)^h d^{r-2}$ on every
level. Indeed all proper smaller levels give this value by
pullback, leaving the same average on the single unit orbit.
The calculation takes place in characteristic zero, so a
factorial in this count never enters a cycle denominator.
The value is an $\ell$-adic unit, proving the generator claim.

For the finite field assertion lift the specified roots to
the unramified local field with this residue field by Hensel's
lemma. The formulas in characteristic zero base change from a
number field. Specialize the cycle by taking its closure over
the valuation ring and intersecting with the special fiber
\cite[\S20.3]{FultonFive}. Smooth proper base change for the
ambient Fermat hypersurface preserves the cycle class,
projectors and pairing. This step requires no smoothness of
the special fiber of $Y_d$.
\end{proof}

\subsection{The integral lattice behind an orbit of odd order}
For an odd prime power $m=r^a$, write $U_m=(\Z/m)^\times$.
Let $D_m$ be free on unit symbols with $[-x]=-[x]$,
so that one representative per pair gives a basis. Extend the
notation to nonzero nonunits recursively by
\[
             [rx]=\sum_{j=0}^{r-1}[x+jm/r]\qquad (rx\ne0).
\]
The lifts form a full fiber, so the convention is independent
of the choice of $x$ and respects signs. Set
$w(\alpha)=\sum_j[a_j]$. On $D_m$ put
$\partial[x]=x\bmod m$, $L_m=\ker\partial$.
The recursion preserves this formula since $r$ is odd.
Each $w(\alpha)$ lies in $L_m$. Write $\sigma[x]=[px]$,
$f=\operatorname{ord}_m(p)$ and $N=\sum_{j=0}^{f-1}\sigma^j$.

\begin{lem}[Integral orbit lifting]\label{fer21:lattice}
Weights of curve labels generate $L_m$. For $f$ odd,
\[
              L_m\cap\ker N=(1-\sigma)L_m .
\]
\end{lem}
\begin{proof}
Set $[0]=0$. Modulo all curve labels the rule $[x]+[y]=[x+y]$
holds by using $(x,y,-x-y)$ when all three entries are nonzero,
and by the sign convention otherwise. The quotient is generated
by $[1]$, killed by $m$ and mapping onto $\Z/m$, as required.

If $f$ is odd no orbit of a unit meets its negative. Orient the
basis by whole orbits. On each orbit the kernel of summation
is generated integrally by successive differences, so any element
on the left is $(1-\sigma)y$ with $y\in D_m$. Its residue
$\partial y$ is fixed by multiplication by $p$. If $p\not\equiv1
\pmod r$ this residue vanishes. If $p\equiv1\pmod m$ there is
nothing to prove. Otherwise put $b=v_r(p-1)$, $1\le b<a$.
The binomial expansion gives $v_r(p^j-1)=b+v_r(j)$: a power
prime to $r$ preserves the valuation and each $r$th power
increments it by one. Hence $f=r^{a-b}$ and
$\partial N[1]=(p^f-1)/(p-1)$ has valuation $a-b$.
This generates the entire fixed subgroup modulo $m$. Subtract
a multiple of $N[1]$ from $y$ to put it in $L_m$ without changing
its difference. The reverse inclusion follows from $N(1-\sigma)=0$.
\end{proof}

The recursion can now be realized by cycles, while the Frobenius
action will be handled by graphs on curves.

\begin{lem}[Zero weight]\label{fer22:zero}
Let a list of labels of degree $m$ have total weight zero in
$D_m$. The sum of its dimensions is even and the normalized
tensor has an algebraic generator over a field containing
$\mu_m$ and, when $m=rd$ with $d>1$, a root of $T^d+r$.
\end{lem}
\begin{proof}
First take the free signed group on \emph{all} nonzero residues,
writing its symbols as $[x]_0$. The kernel of its map to $D_m$
is generated by
\[
      \sum_{j=0}^{r-1}[x+jd]_0-[rx]_0,\quad 1\le x<d.
\]
Indeed each relation replaces a nonunit by letters of strictly
smaller $r$-adic valuation. After elimination only unit letters
remain, with no further relations beyond signs. For $m=r$
the kernel is zero. Each relation is the signed sum of the
entries of $A_x$ from Lemma~\ref{fer22:atom}, and its negative
is obtained by negating all entries. Append such labels to
cancel the original sum in the free signed group. All letters
now pair with their negatives. The appended dimensions are
even and the enlarged list has even total dimension, so the
same holds for the original list. Apply Lemma~\ref{fer21:join}
and contract each extra factor against a generator in its
opposite label from Lemma~\ref{fer22:atom}. The contraction is
cup product followed by integration over the extra factor.
Each pairing is a unit.
\end{proof}

For a unit $u$ define $\theta_u([x])=\langle ux\rangle/m-1/2$.
The sum of the $r$ fractional parts in a fiber is the fractional
part of $urx/m$ plus $(r-1)/2$, proving compatibility with the
recursion. The functionals $\theta_u$ separate points of $D_m$.
Indeed after complexification the odd characters of $U_m$ give
a Fourier basis. On the component for $\chi$ the relevant scalar
up to inversion of $\chi$ is
\[
             \sum_{x\in U_m}\chi(x)\big(\langle x\rangle/m-1/2\big).
\]
Summing over lifts reduces it to the same expression for the
primitive character of conductor $r^b$ inducing $\chi$. There
are no new prime divisors. The result is $-L(0,\chi_{\rm prim})$,
nonzero by the functional equation for odd primitive characters
and Dirichlet nonvanishing at one \cite[Chapters~4--5]{fer21:dir}.

Consider a tensor of labels on Fermat varieties of even total
cohomological degree, normalized by the Tate twist, over a finite
field. Group factors by their underlying prime after raising smaller
powers of the same prime to the largest by the coordinate power map. For the latter
operation a map $X_m^n\to X_d^n$, $d\mid m$, has degree
$(m/d)^{n+1}$, a unit in $W$. Its pullback identifies the line
with the label multiplied by $m/d$, with left inverse the divided
pushforward. These maps are defined over the ground field.

For each group of degree $m$ write $w$ for the sum of its weights.
A necessary condition for a potential Tate line is
\begin{equation}\label{fer21:condition}
                         Nw=0
                 \qquad\text{in each group}.
\end{equation}
Indeed take a common power of Frobenius over a field of size
$P=p^b$ containing all the roots of unity in question. To see
the label convention, write $\chi(z)=z^{(P-1)/m}$ with values
transported from the geometric roots of unity to $W$. For a
diagonal transformation $g=(g_i)$ the fixed points of
$g^{-1}F_P$, where $F_P$ raises coordinates to the $P$th power,
are counted by the diagonal equation with coefficients $u_i^m$
over $\mathbb F_P$, where $u_i^{P-1}=g_i$. This follows by
the coordinate change $x_i=u_i y_i$. Since $\chi(u_i^m)=g_i$
under the chosen identification, expanding the numbers of
$m$th roots in each coordinate shows that the coefficient of
$\prod_i g_i^{-a_i}$ in the point count is
\[
 \frac{1}{P-1}\sum_{\substack{z_i\in\mathbb F_P\\ \sum_i z_i=0}}
       \prod_i\chi^{a_i}(z_i)
   =\frac{1}{P}\prod_i G(\chi^{a_i}).
\]
Here the nontrivial characters vanish at zero. The equality
uses additive orthogonality with any fixed nontrivial additive
character defining the Gauss sums $G$. All nonzero frequencies
give the same product because $\sum a_i=0$. The trace formula
identifies this coefficient with $(-1)^n$ times the eigenvalue
on the label $\alpha$. Thus one can use the same character
convention for all degrees.

The Jacobi sum formula and Stickelberger factorization
\cite[\S3]{fer21:sk} give the normalized valuation
contribution of a label, divided by the degree of the splitting
field over $\mathbb F_p$, as
$f^{-1}\sum_{j=0}^{f-1}\theta_u(\sigma^j w(\alpha))$.
Here the valuation of $p$ is one. In the Jacobi sum the sum of
fractional parts is diminished by one, and normalization subtracts
$n/2$ more, giving this centering on $n+2$ entries.
One uses a common character convention for the labels, replacing
$u$ by $-u$ throughout if needed. A root of unity has valuation
zero at every conjugate place. The parameters $u$ vary independently
for distinct prime bases by the Chinese remainder theorem. Changing
one $u$ to $-u$ shows its contribution is zero separately.
Separation now proves \eqref{fer21:condition}.

\begin{lem}[Removing the Frobenius differences]\label{fer21:odd}
For an odd prime power $m=r^a$ with $f$ odd, every block
satisfying \eqref{fer21:condition} has even total degree
and an algebraic generator of its twisted line over
$\mathbb F_{p^f}$ with a root of $T^{m/r}+r$ adjoined.
\end{lem}
\begin{proof}
By Lemma~\ref{fer21:lattice}, write $w=(1-\sigma)y$ and
$y=\sum_i w(\beta_i)$ for curve labels, using negative labels
for negative coefficients. Append to the original list the
pairs of labels $-\beta_i,p\beta_i$. The new weight is zero.
Each pair added two dimensions. Thus Lemma~\ref{fer22:zero}
gives both the parity assertion and a generator on the enlarged
product.

On the two new slots the graph of the $p$-power map of the
Fermat curve supplies a generator on the opposite labels
$\beta_i,-p\beta_i$ after projection and choice of order.
In fact pullback carries the $-\beta_i$ line to the $-p\beta_i$
line by equivariance with respect to $p$th powers on the
diagonal group. Its composite with pushforward is multiplication
by $p$, a unit. Pairing with the dual of the source identifies
the indicated graph component with this isomorphism.
Cup with the projected graphs and integrate over the appended
curves. Every pairing is a unit, proving the assertion.
\end{proof}

\subsection{Even orders and descent without dividing by orbit sizes}
At even order for an odd prime power $m$, uniqueness of the
unit of order two gives $p^{f/2}\equiv-1\bmod m$.
Put $Q=p^{f/2}$. Frobenius over $\mathbb F_{Q^2}$ acts by $-Q$
on the first cohomology of the Fermat curve. Indeed the Hermitian
curve of degree $Q+1$ dominates it by raising coordinates to
$(Q+1)/m$. This map is separable of degree prime to $p$, so
pullback is injective over $\Q_\ell$. The Hermitian curve has
$Q^3+1$ rational points: in the affine chart the two norms sum
to $-1$, giving $2(Q+1)+(Q-2)(Q+1)^2$ points, with $Q+1$
more at infinity. Its genus is $Q(Q-1)/2$, so equality in the
Weil bound forces all eigenvalues to be $-Q$. Frobenius is
semisimple on the first cohomology by Tate's theorem
\cite{fer21:tate}. This scalar action persists on the lattice.

Each individual label of length $n+2$ can be replaced for the
following argument by curve labels and opposite pairs. More
precisely, choose entries $x,y$ with $x+y\ne0$ and replace them
by their sum, recording $(x,y,-x-y)$. Such entries exist in
any list of length at least three, since $m$ is odd. Iterate
to length two. The original list together with the negatives
of all recorded triangles is paired: every intermediate sum
cancels, and the final pair cancels as well. Exactly $n$ triangles
are used. Lemma~\ref{fer21:join} supplies a cycle on the
hypersurface times the curves in the original label and the
opposite curve labels. Contraction against its curve factors
therefore takes a generator of the ordered tensor of the $n$
curve lines to a generator of the original line. This is the
direction of correspondence needed below. For the reverse
direction one uses the transpose of the cycle constructed with
\emph{all} labels negated, since duality exchanges a label
with its negative.

\begin{prop}[Descent on an orbit of labels]\label{fer21:descent}
For products of hypersurfaces in Theorem~\ref{fer21:main}, every
invariant tensor in an orbit of labeled summands has an algebraic
representative over the ground field with coefficients in $W$.
\end{prop}
\begin{proof}
Split off the ambient factors by hyperplane powers.
Let $q=|k|$ and let $e$ be the orbit length of a nonempty
ordered tuple of primitive labels under multiplication by $q$.
This gives the Galois orbit also for diagonal twists, since
Galois conjugation raises the geometric diagonal transformations
to powers of $q$. Write $k_e/k$ for the extension of degree $e$.
A nonzero invariant on the orbit has a nonzero component on
the chosen line. It is fixed over $k_e$ and the whole normalized
line is then fixed, since $W$ is a domain.

The field $k_e$ need only contain roots of unity for the
orders of the characters that occur. In a factor of degree
$m$ put $s=\gcd(m,a_0,\ldots,a_{n+1})$, $t=m/s$.
The equality $q^e\alpha=\alpha$ is equivalent to $t\mid q^e-1$.
The coordinate $s$-power map
$X_m^n(\mathbf b)\to X_t^n(\mathbf b)$ is defined over $k$,
and identifies the $\alpha/s$ line downstairs with the
$\alpha$ line upstairs by pullback. Indeed it has degree
$s^{n+1}$, an $\ell$-adic unit, and pushforward divided by
that degree is a left inverse on the two free lines.

Reduce each factor in this way. Over $k_e$ adjoin $t$th roots
of its coefficients and rescale coordinates to remove the
twist. Since $\mu_t\subset k_e$, adjoining each root costs a
degree dividing $t$. For each prime $r$ raise the remaining
$r$-power degrees to their largest value $m_r$ by the earlier
coordinate maps. The field $k_e$ already contains $\mu_{m_r}$.
Adjoin also a root of $T^{m_r/r}+r$ for each $r$. This costs
a degree dividing $m_r/r$. The resulting common field $K$
has degree prime to $\ell$ over $k_e$. All transports of the
chosen component and their inverses are integral algebraic
correspondences over $K$.

On the resulting product of Fermat varieties, the transported
tensor is fixed over $K$. Each group of odd residue order
satisfies \eqref{fer21:condition} and contributes an algebraic
generator over $K$ by Lemma~\ref{fer21:odd}. For the remaining
groups use the curve lines above. There are evenly many slots
since the total degree and each removed degree are even.
If there are any such slots, $|K|$ is a square. The scalar on
each is $\pm\sqrt{|K|}$, by taking powers of $-Q$ for its
degree. The product of the signs is positive by invariance of
the full twisted tensor and of the removed generators. Thus the
slots can be paired with equal signs, even across different
degrees.

On each such pair the entire twisted first-by-first cohomology
is fixed and generated integrally by divisors over $K$.
Indeed the principal polarizations and the integral
homomorphism theorem of Tate \cite{fer21:tate} realize the fixed
homomorphisms of the two Tate modules by homomorphisms of
Jacobians with $\Z_\ell$ coefficients. Pulling back the
Poincar\'e class along these maps and the Abel maps based at
$[1:-1:0]$ realizes the corresponding tensors, since Abel
pullback identifies first cohomology integrally and the
Poincar\'e pairing is perfect. Extend to $W$ and project to
the required ordered labels. Contracting back through the
curve correspondences gives a generator over $K$.

Reverse the transports and scale the resulting cycle to give
the original component. Push from $K$ to $k_e$ and divide
by $[K:k_e]$, a unit, since that component was fixed over
$k_e$. Next push from $k_e$ to $k$ without dividing by $e$.
The geometric class is the sum of its $e$ conjugates, each
on a different ordered label, giving the prescribed invariant
also when $\ell\mid e$. Entirely ambient summands have
representatives over $k$ already.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fer21:main}]
The K\"unneth decomposition is integral since the groups are free.
Sum Proposition~\ref{fer21:descent} over the orbits. Fixed parts
commute with the flat extension to $W$ as kernels of Frobenius
minus one. Faithful flatness applied to the cokernel concludes.
\end{proof}

The part of the proof using Hermitian curves allows other
degrees as well. The exponent in the following statement may
vary with the factor.

\begin{cor}[Additional Hermitian quotients]\label{fer22:herm}
Theorem~\ref{fer21:main} still holds after adjoining any number
of diagonal factors of odd degree $m>1$ with
$p^v\equiv-1\pmod m$ for some positive integer $v$, provided
$\ell\nmid m$ for every added factor.
\end{cor}
\begin{proof}
Repeat the reduction to effective character orders in
Proposition~\ref{fer21:descent}. Each effective order $t>1$
in an added factor still has a power of $p$ equal to $-1$.
In the cyclic subgroup generated by $p$ modulo $t$, the
unique element of order two is then $-1$. Thus the Hermitian
curve argument applies with $Q=p^{\operatorname{ord}_t(p)/2}$.
The triangle construction and Lemma~\ref{fer21:join} work for
any odd $t$. Each added factor therefore contributes only
curve scalars of the form $\pm\sqrt{|K|}$ per cohomological
degree on its primitive label, over the same splitting field
$K$ as in the proof. Its normalized valuation contribution
is zero at all places above $p$. The argument for
\eqref{fer21:condition} on the original prime-power groups
is unchanged. The total sign, pairing, and trace arguments
now give the result.
\end{proof}

\subsection{A middle-dimensional example and Jacobians}
The following orbit illustrates why both the distribution
relations and the unnormalized trace matter. It also separates
the finite-field construction from direct specialization of
a class of type $(c,c)$ on the same characteristic-zero model.

\begin{ex}[A primitive orbit in degree twelve]\label{fer22:example}
Take $X_{49}^{12}$ over $\mathbb F_2$ and $\ell=3$. Concatenate
the three lists
\[
  (1,8,15,22,29,36,43,42),\qquad
  (13,13,23),\qquad (23,23,3).
\]
The first is $A_1$ for $r=d=7$. The last two are $\beta$
and $-2\beta$. Their normalized tensor is generated by a
projected Frobenius graph, and the first line by the Aoki
cycle with $\gamma=1$. Two joins produce the full primitive
label, with degrees shifting from $6+1+1$ to $12$.
All operations are defined over $\mathbb F_{2^{21}}$ since
$\operatorname{ord}_{49}(2)=21$ (the order modulo seven is
three and $2^3=1+7$). The trace to $\mathbb F_2$ generates the
invariants on this orbit over $W$ even though $3\mid21$.
In the complex Fermat lift the entries sum to $6\cdot49$,
so the two Hodge indices are $5$ and $7$ by the residue
description. Thus even the selected component of this trace
cannot be obtained by specializing a Hodge class from that
lift with the compatible projectors.
\end{ex}

For a Jacobian the orbit of an exterior monomial can be
shorter than the orbit of the same entries in a fixed order.
We record a bound on the loss in this step.

\begin{cor}[Jacobian factors]\label{fer21:jac}
In Theorem~\ref{fer21:main} one may replace curves by their
Jacobians for the geometric assertion, meaning classes fixed
by an open subgroup and represented over $\bar k$.
For the assertion over $k$, fix a K\"unneth component and
let $j_i>0$ be the cohomological degrees of the active
Jacobian factors, with defining curve degrees $m_i=r_i^{a_i}$.
Put $q=|k|$ and
\[
 B=\operatorname{lcm}_i\gcd(j_i,\operatorname{ord}_{r_i}(q)),
 \qquad \operatorname{lcm}(\varnothing)=1 .
\]
The cokernel on this component is killed by the $\ell$-part
of $B$. In particular the assertion over $k$ holds when
$\ell\nmid B$, including every codimension $c$ with $\ell>2c$.
\end{cor}
\begin{proof}
Use the integral exterior algebra description of the cohomology
of a Jacobian. Over $W$, a basis in degree $j_i$ consists of
wedges of distinct first-cohomology lines of the curve, taken
in a chosen order. The Galois action on these lines agrees
with that on the curve since Abel pullback on first cohomology
is independent of the base point. Frobenius permutes the
monomial lines, with the exterior signs included in its action.

Consider an orbit of length $e$ of such a tuple, retaining the
individual labels on the hypersurface factors. Over $k_e$ the
sets of curve labels are stable. Let $u_i$ be the order of
$q^e$ modulo $m_i$. Each constituent label in the $i$th wedge
has order $r_i^b$ for some $1\le b\le a_i$, so its orbit
under $q^e$ has length $\operatorname{ord}_{r_i^b}(q^e)$.
These lengths all have the same $\ell$-part as $u_i$ since
the kernel of reduction to units modulo $r_i$ is an $r_i$-group
and $\ell\ne r_i$. Hence the $\ell$-part of $u_i$ divides
$j_i$ and also divides $\operatorname{ord}_{r_i}(q)$.
Adjoining the roots of unity for the active curves costs
degree $\operatorname{lcm}_i u_i$ over $k_e$, with $\ell$-part
dividing $B$. Acquiring rational base points by extracting
roots of the defining coefficients then costs degree prime
to $\ell$.

Over this field every ordered curve label is preserved.
A fixed component lifts to a fixed ordered tensor on a product
of curves, because the wedge map restricts to an isomorphism
on the one chosen ordering. Apply Theorem~\ref{fer21:main}.
The normalized Poincar\'e class on curve times Jacobian
induces the inverse of Abel pullback on first cohomology up
to sign by the unimodular principal polarization. Apply it
in each slot and pull back along the diagonal of each Jacobian
to multiply. The wedge has coefficient one. Pushing back to
$k_e$ multiplies the component by the extension degree, whose
unit part can be removed. The trace to $k$ then visits every
monomial line in the orbit once. Summing over the orbits and
descending coefficients by faithful flatness proves the bound.
For open stabilizers one can first extend until all labels
are split and the class is fixed, which gives the geometric
assertion.
\end{proof}

\section{Products of conjugates and the cost of pairing}\label{nr22:sec}
The loss in Corollary~\ref{fer21:jac} arises on passing from a set
of labels to an ordered list. We keep whole orbits instead. In
odd residue order, one representative per orbit already satisfies
the valuation test. In even residue order, the sign of a cyclic
permutation decides which smaller blocks can be used. We first
record two integral facts used in both arguments.

\subsection{Two operations on cycles}
Let $K$ be a finite field, $K_h$ its extension of degree $h$, and
$F$ geometric Frobenius over $K$. As in Section~\ref{fer21:sec},
$W$ is the unramified coefficient ring with the required roots
of unity, held constant under Galois action. We use the
cycle class in geometric cohomology throughout.

\begin{lem}[A product over an orbit]\label{nr22:norm}
Let $Z$ be smooth projective over $K$. If $z$ is a cycle on
$Z_{K_h}$ of codimension $c$ with coefficients in $W$, then
\[
                  \prod_{i=0}^{h-1} F^i\operatorname{cl}(z)
\]
is represented by a cycle on $Z$ of codimension $hc$ with the
same coefficient ring. No restriction on $h$ is needed.
\end{lem}
\begin{proof}
Use the Weil restriction of $Z_{K_h}$ to $K$, which becomes
a product of $h$ copies of $Z$ over $K_h$. On these factors put
the exterior product of the conjugate cycles in the order of
the embeddings. This is invariant as a cycle for the descent
action, which permutes the factors. For coefficients in $W$,
expand on representatives before descent. Each orbit of
irreducible components has constant coefficient and is the
base change of its descended cycle with multiplicity one,
since the field extension is separable. This is the cycle
construction of Weil transfer \cite{nr22:kar}. Pull the descended
class back along the natural map from $Z$ to the restriction.
After base change this is the diagonal, so compatibility of
cycle classes with pullback on smooth varieties gives the
formula. Only the existence of a representative is used.
\end{proof}

The second operation is needed when an unordered pair is
preserved and neither of its entries is rational over the field.
For an abelian variety over $K$, every invariant in geometric
$H^2(1)$ with coefficients in $W$ is a divisor class over $K$.
Indeed Tate's theorem \cite{fer21:tate} gives the rational
assertion. Over the algebraic closure the Kummer sequence has
cokernel the $\ell$-adic Tate module of the Brauer group after
mapping the N\'eron--Severi lattice tensored with $\Z_\ell$ to
$H^2(1)$. This cokernel is torsion free by the inverse limit
description. Consequently each integral invariant lies in that
lattice. The lattice is free for an abelian variety. Invariants
commute with flat extension of scalars, being kernels of $F-1$.
An invariant N\'eron--Severi class lifts to an invariant line
bundle by surjectivity of Frobenius minus one on the geometric
points of the dual abelian variety. This map is an isogeny
since its kernel is finite. The line bundle descends because
the Brauer group of a finite field vanishes.

\subsection{Reduction to orbits of prime power length}
Take one orbit of monomial lines as in
Corollary~\ref{fer21:jac}, with a nonzero invariant and orbit
length $e$. It suffices to work on one normalized line over
$k_e$, its stabilizer field. The action on that line is trivial
since a nonzero element is fixed in a free line over a domain.
An extension of $k_e$ of degree prime to $\ell$ is harmless.
Push a representative of the prescribed component back and
divide by this unit degree. Tracing the result to $k$ then
recovers all the components with multiplicity one.

We make the following choices over such an extension $K$.
For each underlying prime $r$, take $m$ to be the highest power
of $r$ occurring in the product. First remove the part prime to
$\ell$ of the residue order of $|k_e|$ modulo every $m$ by one
extension of degree the least common multiple of those parts.
Next extract the necessary roots of diagonal coefficients
and of $-r$ from Lemma~\ref{fer22:atom}. Each extraction of an
$r$th root costs degree one or $r$. If $r$ does not divide the
order of the multiplicative group, raising to $r$ is bijective.
Otherwise the field contains $\mu_r$ and Kummer theory applies.
Iteration proves the assertion for all these extractions.
Rescaling the coordinates transports character lines without
mixing them. On the curve factors this also transports the
Jacobians. We can now work with Fermat equations.

Write $|K|=p^d$ and put
\[
 f=\operatorname{ord}_m(p),\qquad g=\gcd(f,d),\qquad
 h=f/g=\operatorname{ord}_m(|K|).
\]
Here $h$ is an $\ell$-power. Reduction of units modulo $m$ to
units modulo $r$ has $r$-power kernel, so every nonzero label
for this prime has orbit length exactly $h$, even at lower
conductor. In particular
\[
       v_\ell(h)=\max\{v_\ell(\operatorname{ord}_r(|k|))
                         -v_\ell(e),0\}.
\]
For an ordered primitive hypersurface slot we necessarily have
$h=1$. For a Jacobian, the selected set of labels in each copy
is a union of whole orbits of length $h$. Ambient slots are
already represented by hyperplane powers and may be removed.

When comparing different powers of $r$ we transport curve
slots to degree $m$ by coordinate maps and back by the divided
pushforwards in Section~\ref{fer21:sec}. This can be done on
ordered slots over a splitting extension before taking any
exterior product. To multiply on a Jacobian, use the
Poincar\'e correspondence of Corollary~\ref{fer21:jac} in each
slot and then the diagonal. Distinct entries within that copy
give a basis wedge, with no factorial. Slots on different
copies remain distinct even when they have the same label.

\begin{lem}[Odd residue order]\label{nr22:odd}
For $f$ odd the whole block of this prime has even degree
and an algebraic generator after normalization over $K$.
\end{lem}
\begin{proof}
For $h=1$ apply Lemma~\ref{fer21:odd} to all ordered slots
and multiply on the Jacobians. Its valuation hypothesis
\eqref{fer21:condition} holds separately at each underlying
prime. Indeed over a common splitting extension each wedge
lifts to an ordered tensor with the same eigenvalue.

If $h>1$ only Jacobian slots occur for this prime. Take one
representative from each selected orbit in each copy. Let
$w_0$ be the sum of their weights at level $m$ and $w$ the sum
for the whole block. The operator $N$ of
Section~\ref{fer21:sec} is unchanged on composition with any
power of the action of $p$. Therefore
\[
                     0=Nw=hNw_0 .
\]
The group $D_m$ is free over $\Z$, giving $Nw_0=0$. This step
is an implication between equalities of integers. It does
not divide a cycle by $h$. Lemma~\ref{fer21:odd} gives even
degree and a generator on the representatives over $K_h$,
which contains $\mu_m$ and the chosen root of $T^{m/r}+r$.
Multiply on the Jacobians. Apply Lemma~\ref{nr22:norm} to
this cycle on the product of the Jacobians. Its conjugates
use disjoint labels within each copy and cover the desired
sets exactly. Frobenius moves bases by units and reordering
contributes only a sign, so the result generates the line.
\end{proof}

\subsection{Even residue order and the exterior sign}
For $f$ even we have $p^{f/2}\equiv-1\bmod m$. The Hermitian
curve calculation in Section~\ref{fer21:sec} gives, on each
curve slot attached to this prime,
\[
                   F^h=(-1)^{d/g}|K|^{h/2}.
\]
This also follows at lower levels by pullback to the top curve.

\begin{lem}[An even orbit]\label{nr22:even}
If $h$ is even, the wedge of a whole orbit of $h$ entries
in a single Jacobian has an algebraic generator over $K$
after twisting by $h/2$.
\end{lem}
\begin{proof}
The action of $F^{h/2}$ interchanges the first entry and
its opposite, since the unique unit of order two modulo any
positive power of $r$ is $-1$. Its square is $F^h$, equal to
$-|K|^{h/2}$ on the first line because $\gcd(d/g,h)=1$.
In a basis $u,F^{h/2}u$ the determinant of the interchange
is therefore $+|K|^{h/2}$. The two-entry wedge twisted by
one is fixed over $K_{h/2}$. It has a divisor representative
there by the degree-two argument above. Apply
Lemma~\ref{nr22:norm} from $K_{h/2}$ to $K$. The pairs
cover the orbit exactly once, even when $\ell=2$.
\end{proof}

We are left with even $f$ and odd $h$. If such slots
remain, $d$ is even. For a Jacobian orbit the determinant of
$F$ on its entries is
\[
           (-1)^{h-1}(-1)^{d/g}|K|^{h/2}
                         =s|K|^{h/2},\qquad s=(-1)^{d/g}.
\]
For an ordered primitive hypersurface slot we have $h=1$.
Replace it by the curve lines of the triangle construction in
Section~\ref{fer21:sec} over $K$, retaining each occurrence
as a separate slot. Each such line has the same formula with
$h=1$. The remaining number of entries is even. The product
of the displayed signs is positive, since the full normalized
line is fixed and all removed blocks have fixed generators.
Thus for each sign the number of remaining orbits is even.

\begin{prop}[A sufficient pairing]\label{nr22:pairs}
Suppose for each sign and each odd length the number of
remaining orbits of that sign and length is even. Then the
chosen normalized line has an algebraic generator over $K$.
\end{prop}
\begin{proof}
Pair orbits of equal length $h$ and equal sign. Choose one
entry per orbit in the pair. On their ordered product the
two scalars of $F^h$ multiply to $|K|^h$. Thus a generator
after twisting by one is realized by a divisor over $K_h$
on two curve copies, by the integral homomorphism argument
in Proposition~\ref{fer21:descent}. Transfer the slots
destined for Jacobians and multiply on a shared Jacobian
when appropriate. Distinct labels within one copy guarantee
a unit coefficient. When $h>1$ both slots come from Jacobians.
The product of conjugates of this divisor class over $K$,
as in Lemma~\ref{nr22:norm}, covers the two orbits exactly.
For $h=1$ no norm is necessary. Multiply these classes for
all pairs, contract the curve replacements back to the
hypersurfaces, and include the generators of
Lemmas~\ref{nr22:odd} and~\ref{nr22:even}. All operations
identify the specified lines by units.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{nr22:main}, except for the minimum]
For $\ell=2$ all odd lengths are one. For $\ell$ odd and
all $a_r$ equal, all remaining orbits have the same length
$\ell^{\max(a_r-v_\ell(e),0)}$. In either case the sign
count proves the hypothesis of Proposition~\ref{nr22:pairs}.
Return the chosen component from $K$ to $k_e$ by divided
trace and then to $k$ by undivided trace as above. Sum over
all orbits and use faithful flatness of $W$ over $\Z_\ell$.
The equality of the $a_r$ persists over any extension of
degree $t$, since each is replaced by $\max(a_r-v_\ell(t),0)$.
Without the equality take $t=\ell^{\max(\{0\}\cup\{a_r\})}$.
An invariant over $k$ is represented over the extension.
Pushforward then represents $t$ times that invariant over $k$.
\end{proof}

\subsection{An exact cost for choosing pairs}
Suppose $\ell$ is odd. Let $G$ be the cyclic group generated
by the permutation of the remaining entries under $F$, ignoring
the scalars. For the empty set take the trivial group. Color
an entry by the sign of its orbit. Let $n_{s,j}$ count the
orbits of sign $s$ and length $\ell^j$ and put
\[
 b=\max\big(\{0\}\cup
       \{j:n_{s,j}\text{ is odd for some }s\}\big),\qquad
 H=\langle F^{\ell^b}\rangle\subseteq G .
\]
A matching is a partition of the entries into pairs of
equal color. To interpret auxiliary states use the setting
of Section~19~\cite{series5} over an algebraically closed field
of characteristic zero. For a nonzero invariant tensor $C$
on at least three sites let $\Omega(C)$ denote its set of
indecomposable summands on minimal supports. An equivariant
choice assigns a matching to each member of $\Omega(C)$
and commutes with $G$. Equivalently it pairs the summands
of the permutation diagonal on the entries tensored with
$C$, preserving color and the projection to $\Omega(C)$,
by Lemma~19.1~\cite{series5}. For the empty set use the unique
empty matching.

\begin{thm}[Minimum for a choice of matchings]\label{nr22:cost}
The least extension degree of $K$ admitting a Frobenius-stable
matching is $\ell^b$. An equivariant choice exists exactly
for the auxiliary states uniform for $H$ in $G$. Each of
their nontrivial cut ranks is divisible by $\ell^b$, and
all these minima are attained together. The corresponding
orbit contribution to the original invariant becomes
algebraic over $k$ after multiplication by $\ell^b$.
\end{thm}
\begin{proof}
A stable pairing gives a fixed-point-free equivariant
involution. On an odd transitive cyclic set an equivariant
self-map is a translation and cannot be such an involution.
Thus entire orbits must be matched bijectively in pairs
of the same length and color. Conversely those bijections
exist whenever the counts are even.

Under $F^{\ell^u}$ each orbit splits into $\ell^{\min(u,j)}$
orbits of length $\ell^{\max(j-u,0)}$. The sign on each is
unchanged, as the power of the old scalar is odd. For
$j>u$ the resulting lengths are distinct for distinct $j$
and the count of each color has its old parity. For $j\le u$
the orbits become singletons. Their total for each color
is even once all longer counts are even, by the even total
of that color. A degree factor prime to $\ell$ does not
alter the subgroup of $G$ or the prescribed colors.
Consequently the subgroups admitting a matching are exactly
those contained in $H$. This proves the minimum. For degree
$\ell^b$ the signs still are the actual signs, so
Proposition~\ref{nr22:pairs} and pushforward give the
assertion about the invariant.

An equivariant choice on a transitive part of $\Omega(C)$
exists precisely when the stabilizer of a point fixes some
matching. Choose it at that point and transport it around
the orbit. By the preceding paragraph this is equivalent to
a $G$-map from $\Omega(C)$ to $G/H$. Theorem~19.3~\cite{series5}
and Corollary~19.4~\cite{series5} give the uniform lifting criterion
and the cut ranks, attained by the diagonal on $G/H$.
This completes Theorem~\ref{nr22:main}.
\end{proof}

The colors in this minimum are fixed over $K$. The minimum
concerns the indicated construction, with the pairing chosen
on the entries. It does not bound from below the degree of
definition of an arbitrary algebraic cycle.

\begin{ex}[Two unequal odd lengths]\label{nr22:mixed}
Over $\mathbb F_{16}$ take the Fermat Jacobians of degrees
$5$ and $13$ and $\ell=3$. The orders of $2$ are $4$ and
$12$, giving $h=1,3$ and both signs negative. In each factor
start with the curve label $(1,1,-2)$ and wedge all entries
of its orbit. The product has degree four and its twist by
two is fixed. There is one orbit of each length and $b=1$.
Three times this class over $W$ is algebraic over the base.
The matching argument stops at this multiple. Corollary~\ref{obs23:five}
and Theorem~\ref{cycles23:main} give two constructions of the class itself.
\end{ex}

The result is stable under geometric operations beyond
the diagonal equations themselves.

\begin{cor}[Quotients of the curves]\label{nr22:quot}
In Theorem~\ref{nr22:main} one may replace a Jacobian by the
Jacobian of any smooth projective geometrically connected
curve receiving a finite map over $k$ of degree prime to
$\ell$ from the original curve. One may also pass across
isogenies of degree prime to $\ell$ over $k$.
\end{cor}
\begin{proof}
For a map of curves of degree $D$, pullback and norm on
Jacobians compose to multiplication by $D$ on the smaller
Jacobian. Pull a class back by the norm, represent the
prescribed multiple by a cycle, and pull it back by the
other map. On degree $j$ this multiplies by $D^j$, a unit.
With several factors use the cohomological K\"unneth
decomposition on invariants before applying this operation.
For an isogeny use pullback and pushforward, whose composite
in this order multiplies by the degree. In the other direction
the composite is a sum over translations by the kernel with
their lengths. Translations act trivially on cohomology,
so this composite is the same scalar.
\end{proof}

For example, if $m$ is an odd prime and $a,b,a+b$ are
nonzero modulo $m$, take positive representatives for $a,b$.
On $u^m+v^m+1=0$ the functions
$x=-u^m$ and $y=(-u)^a(-v)^b$ satisfy
$y^m=x^a(1-x)^b$. Over the algebraic closure the map to the
$x$-line has degree $m^2$ by independence of the two Kummer
classes at $0$ and $1$. The intermediate cover has degree
$m$ by the valuation at $0$. Thus the induced map to its
smooth projective model has degree $m$, as required.

\section{Integral determinants from abelian quotients}\label{obs23:sec}
We first give a lattice argument for any abelian variety over
a finite field. The relevant quotient need only exist up to
isogeny. The passage to an integral determinant requires a
separate saturation step. We then apply the argument to the
exterior powers in Section~\ref{nr22:sec} with unrestricted orbit lengths.

\subsection{From a rational subspace to a primitive integral class}
Let $K$ have cardinality $q$ and characteristic $p$, let
$\ell\ne p$, and let $F$ be geometric Frobenius over $K$.
For an abelian variety $A/K$ put
\[
       M_A=H^1(\bar A,\Z_\ell),\qquad V_A=M_A\otimes_{\Z_\ell}\Q_\ell .
\]
We use the canonical exterior algebra description of cohomology.
Write $\mathcal Z^c_K(A)$ for the image of
$\mathrm{CH}^c(A)\otimes\Z_\ell$ in geometric $H^{2c}(c)$.
This image is a closed submodule. Indeed a submodule of a
finite free $\Z_\ell$-module is finitely generated and hence
is the compact image of a finite power of $\Z_\ell$.

\begin{lem}[Saturation of a quotient determinant]\label{obs23:sat}
Let $D\subset V_A$ be an $F$-stable subspace isomorphic as
a Frobenius module to $V_B$ for some abelian variety $B/K$
of dimension $c$. Then
\[
             \left(\bigwedge^{2c}(M_A\cap D)\right)(c)
                         \subseteq \mathcal Z^c_K(A).
\]
\end{lem}
\begin{proof}
Put $r=2c$ and suppose $r>0$, since the degree-zero assertion
is immediate. First let $D$ be the image of pullback by a
surjection $u:A\to B$ over $K$. Take
$L=(\ker u)^\circ_{\mathrm{red}}$, an abelian subvariety since
$K$ is perfect. The quotient map $v:A\to A/L$ is followed by
an isogeny onto $B$. This gives the same rational subspace.
The exact sequence of integral Tate modules for $L,A,A/L$
dualizes to a saturated inclusion $v^*M_{A/L}\subset M_A$.
Indeed over the algebraic closure any $\ell^n$-torsion point
of $A/L$ lifts to a point of $A$ whose $\ell^n$-multiple
belongs to $L$. Subtract an $\ell^n$-division point in $L$.
The kernels on torsion form a surjective inverse system.
This proves the exactness and the asserted saturation.
Thus $v^*M_{A/L}=M_A\cap D$. Pullback of the class of the
origin of $A/L$ gives a generator of the twisted determinant
since that point generates integral top cohomology.

In general choose an equivariant injection $i:V_B\to V_A$
with image $D$. By Tate's theorem \cite{fer21:tate}, pullbacks
by elements of $\operatorname{Hom}_K(A,B)\otimes\Q$ are dense
in the space of equivariant maps over $\Q_\ell$. Indeed after
tensoring with $\Q_\ell$ this is an isomorphism, and rational
coordinates are dense. Choose a sequence $i_n$ of these
pullbacks tending to $i$. A nonzero maximal minor stays nonzero
for large $n$. Clearing rational denominators then gives
surjections of abelian varieties, since the rank of pullback
on first cohomology is twice the dimension of the image.

Choose a basis of $V_B$ mapping under $i$ to a basis of
$M_A\cap D$. This intersection spans $D$ by clearing
denominators in any basis of $D$. It is saturated because
$\ell x\in D$ implies $x\in D$, so the latter
basis extends to one of $M_A$. For large $n$ the images under
$i_n$ lie in $M_A$ with the same independent residues modulo
$\ell$. They generate the saturated intersection with
$i_n(V_B)$, even if the cleared homomorphism itself has
disconnected kernel. Their top wedges, with a fixed basis of
the twist, belong to $\mathcal Z^c_K(A)$ by the first step.
They converge to the required generator. Closedness completes
the proof.
\end{proof}

This proof uses finite cycle combinations. Equivalently one
may take finitely many of the approximating classes generating
the submodule spanned by the entire sequence. That submodule
already contains the limit.

\subsection{The local multiplicity condition}
Suppose now that $q$ is a square and $\ell$ is odd. Fix
$\lambda=\pm\sqrt q$ and write $U=\lambda^{-1}F$ on $M_A$.
For a list of powers $h_i$ of $\ell$, allowing $1$, and
vectors $v_i\in M_A$ with $U^{h_i}v_i=v_i$, form the wedge
\[
 D(\boldsymbol v)=
       \bigwedge_i\bigl(v_i\wedge Uv_i\wedge\cdots\wedge
                                      U^{h_i-1}v_i\bigr).
\]
Assume the number of lists of entries, one for each $i$, is
even. Thus $\sum_i h_i=2c$ is even. We regard this wedge
in degree $2c$ with twist $c$, using a fixed generator of
the twist. The cyclic shifts have positive sign. The factor
$\lambda^{2c}=q^c$ cancels the twist.

\begin{prop}[Realization of whole orbits]\label{obs23:real}
For $j\ge1$ put $m_j=\#\{i:\ell^j\mid h_i\}$. If
\[
       m_j\operatorname{ord}_{\ell^j}(p)\equiv0\pmod 2
                    \qquad(j\ge1),
\]
then $D(\boldsymbol v)\in\mathcal Z^c_K(A)$. For nonzero
wedge this condition is necessary for the rational span of
the entries to be the first cohomology of an abelian variety
over $K$.
\end{prop}
\begin{proof}
We need only consider a nonzero wedge. The entries form a
basis of their rational span. Frobenius on that space is
semisimple with characteristic polynomial
\[
                        \prod_i (T^{h_i}-\lambda^{h_i}).
\]
We use the polynomial form of Honda--Tate theory
\cite{obs23:honda,obs23:waterhouse}, as recorded in the
published version of \cite[Remark~2.2]{obs23:polynomial}.
For a monic integral polynomial of even degree with all
complex roots of modulus $\sqrt q$, the real roots must
have even multiplicity. For each irreducible factor $g$ over
$\Q_p$ of multiplicity $\mu$ one also needs
$\mu\,v_p(g(0))/v_p(q)$ integral. These conditions suffice.

Here the only real root is $\lambda$, occurring evenly often.
All other roots of exact relative order $\ell^j$ have the form
$\lambda\zeta$ with $\zeta$ primitive of that order and
multiplicity $m_j$. Their local degrees at $p$ equal
$\operatorname{ord}_{\ell^j}(p)$ since roots of unity of
order prime to $p$ lift from the residue field. Every root
has valuation $v_p(q)/2$, giving exactly the stated parity.
Under this condition there is a $B/K$ with the indicated
polynomial. Its Frobenius is semisimple, hence its rational
$\ell$-adic representation is the desired span. Apply
Lemma~\ref{obs23:sat}. The wedge may be a multiple of the
primitive generator, which suffices here.
\end{proof}

If $\operatorname{ord}_\ell(p)$ is even all the local degrees
in this test are even. If it is odd, the order at every higher
power remains odd, since the kernel of reduction has odd
order. In that case the parity condition requires even
multiplicity of each length, by taking successive differences
and using evenness of the total number of orbits. This
necessity concerns realization of the subspace by a quotient.
It gives no obstruction to an arbitrary algebraic cycle.

\subsection{Coefficient extension and unequal orbits}
The entries used in the Fermat decomposition have coefficients
in $W$. An argument over $\Q_\ell$ on their span would presuppose
that this span descends. We avoid that assumption by grouping
terms in a multilinear expansion.

\begin{lem}[Integral expansion over the coefficient ring]\label{obs23:expand}
Suppose $\operatorname{ord}_\ell(p)$ is even. The preceding
wedge construction gives an element of
$\mathcal Z^c_K(A)\otimes_{\Z_\ell} W$ for any
$v_i\in M_A\otimes_{\Z_\ell} W$ satisfying $U^{h_i}v_i=v_i$,
where $W$ is a finite free commutative $\Z_\ell$-algebra
acted on trivially.
\end{lem}
\begin{proof}
Take a $\Z_\ell$-basis $(b_t)$ of $W$ and write
$v_i=\sum_t b_t v_{it}$. Each $v_{it}\in M_A$ satisfies
$U^{h_i}v_{it}=v_{it}$. In the wedge expansion index the
positions by $(i,a)$ with $0\le a<h_i$. A term assigns an
index $t(i,a)$ to each position, with entry $U^a v_{i,t(i,a)}$.
The coefficient $\prod_{i,a} b_{t(i,a)}$ is constant under
simultaneous cyclic shift of all rows. The action of $F$
on the twisted term without its coefficient is precisely this
shift. There is no exterior sign, and the twist removes
$\lambda^{2c}$.

Take one orbit of assignments of length $L$, an $\ell$-power.
Its representative is constant on each cycle of the shift by
$L$ positions in each row. Row $i$ splits into
$\gcd(h_i,L)$ rows of length $h_i/\gcd(h_i,L)$ under this
shift. Up to reordering, the representative is therefore a
wedge of the preceding form with integral initial vectors,
over the field $K_L$ of degree $L$ over $K$, with Frobenius
$F^L$ and scalar $\lambda^L$. The total number of new rows
is even because each old row gives an odd number of them.
Proposition~\ref{obs23:real} applies, including when the
wedge is zero. Push the cycle from $K_L$ to $K$ and multiply
by the common coefficient. Its geometric class is exactly the
sum indexed by this orbit of assignments. Repetitions of the
same cohomology class contribute with their required
multiplicity. No division by $L$ occurs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{obs23:main}]
Use the reduction to a field $K$ and the notation $f,g,h$
in Section~\ref{nr22:sec}. The odd-$f$ blocks have generators
by Lemma~\ref{nr22:odd}. If no slots remain, the trace
argument already finishes the proof. Otherwise $|K|$ is
a square because each remaining $f$ is even and every $h$
is odd. Replace the ordered primitive hypersurface entries
by curve slots using the triangle correspondences over $K$.
Realize each such slot in the first cohomology of a separate
Jacobian via the inverse Abel correspondence of
Corollary~\ref{fer21:jac}. The curves now have the indicated
Fermat model over $K$ and thus have the required base points.

For each selected Jacobian orbit take a basis of one line and
successive images under $U=F/(s\sqrt{|K|})$, where
$s=(-1)^{[K:\mathbb F_p]/g}$ as in
Section~\ref{nr22:sec}. The formula for $F^h$ there gives
$U^h=1$ on the line. All these images are bases, since
the scalar and Frobenius act by integral isomorphisms. For
an ordered curve slot the same assertion has $h=1$.
For either sign the number of orbits of that sign is even by
the determinant calculation before Proposition~\ref{nr22:pairs}.
Apply Lemma~\ref{obs23:expand} on the product of the Jacobians
to the rows of each sign separately. Multiply the resulting
classes. The entries in each Jacobian copy are distinct,
so the product is a generator with unit coefficient.
Pull the extra slots back to their curves and undo the
triangle correspondences. This realizes the normalized
component over $K$.

Use the divided trace to the stabilizer field, the undivided
trace to the base, and faithful flatness in the coefficients,
exactly as in the proof of Theorem~\ref{nr22:main}. A finite
extension changes neither $p$ nor $\operatorname{ord}_\ell(p)$,
so the same proof works over every such extension.
Corollary~\ref{nr22:quot} continues to apply by its proof.
\end{proof}

We now locate the determinant class for the two Jacobians, including its complementary degree.

\begin{cor}[The class in degrees five and thirteen]\label{obs23:five}
For the two Jacobians in Example~\ref{nr22:mixed} over
$\mathbb F_{16}$ at $\ell=3$, a generator of the stated
twisted line over $W$ is algebraic over the ground field.
The integral cycle map is surjective in all codimensions on
every product of powers of the two Jacobians.
\end{cor}
\begin{proof}
Here $\operatorname{ord}_3(2)=2$. More explicitly the rows
have lengths $1$ and $3$ and $\lambda=-4$. For nonzero
integral terms with those lengths the polynomial is
\[
             (T+4)(T^3+64)=(T+4)^2(T^2-4T+16).
\]
The quadratic has discriminant $-48$ and is irreducible over
$\Q_2$ since the nontrivial cube roots of unity have local
degree two. The two factors on the right are realized by
elliptic curves of traces $-8$ and $4$, respectively, by
the same Honda--Tate test. This gives a surface for
Lemma~\ref{obs23:sat}. In the expansion over $W$, the only
other assignments have orbit length three. Over the cubic
extension all four entries then have scalar $-64$ and the
undivided trace supplies their orbit sum. This constructs the
class without the factor three. The assertion for powers follows
from Theorem~\ref{obs23:main}.
\end{proof}

In particular the auxiliary rank in Theorem~\ref{nr22:cost}
can exceed the multiplier required for algebraicity. The
quotient construction here does not choose a matching.

\subsection{Scope of the determinant criterion}
The proof requires no diagonal equation once an integral basis
permuted by normalized Frobenius is available. The following
form isolates that application.

\begin{cor}[A permutation lattice after extension]\label{obs23:permutation}
Assume $\ell$ is odd and $\operatorname{ord}_\ell(p)$ is even.
Let $A$ be an abelian variety over a finite field $k$ of
characteristic $p$. Suppose that over an extension $K/k$ of
degree prime to $\ell$, with $q=|K|$ a square, $F/\sqrt q$
permutes some basis of $M_A\otimes W$ in orbits of
$\ell$-power length. Here $W$ is a nonzero finite free
commutative coefficient algebra as in Lemma~\ref{obs23:expand}.
On all powers of $A$ the integral map onto geometric invariants
is surjective in every codimension over $k$ and every finite
extension.
\end{cor}
\begin{proof}
For a finite extension of $k$ first take its compositum with
$K$. The relative degree is prime to $\ell$ and normalized
Frobenius is raised to a power, so the hypothesis persists.
By trace it suffices to prove the assertion under the basis
hypothesis itself. Use the concatenated basis on a power.
The normalized action permutes exterior monomials up to sign.
Over the stabilizer field of a given monomial, the permutation
on its entries has odd cycles and hence positive sign.
Their number is even in even degree.
Lemma~\ref{obs23:expand} over that field realizes a generator.
Trace over the orbit of the monomial and descend coefficients
as before.
\end{proof}

When the order is odd, even a very small pair of orbits can
require a different cycle construction.

\begin{ex}[A failure of realization by a single quotient]\label{obs23:seven}
Take the Fermat Jacobians of degrees $5,13$ over
$\mathbb F_{7^4}$, with $\ell=3$. There is a nonzero integral
invariant wedge in degree four, twisted by two, whose line
is not the pullback of top cohomology from an abelian surface
quotient over this field.
\end{ex}
\begin{proof}
The orders of $7$ modulo $5,13$ are $4,12$. Thus $U=F/(-49)$
is the identity on the first module and has cube one on the
second. The latter contains a rational cyclic subspace of
dimension three. Indeed a triple of character lines is
permuted transitively after coefficient extension. The three
translates of a basis vector in the first line span the
three lines, so the minimal polynomial after extending
coefficients has degree at least three. Since $U^3=1$, its
minimal polynomial over $\Q_3$ is $T^3-1$, which has two
distinct irreducible factors there. Choose a vector with
nonzero projection to both factors and scale into the lattice.
Its three translates are independent. Wedge these with a
nonzero integral entry from the first module.
Since $\operatorname{ord}_3(7)=1$, the single nontrivial
cyclotomic block violates Proposition~\ref{obs23:real}.
A nonzero decomposable wedge recovers its rational span as
the kernel of exterior multiplication by that wedge on
degree one. A surface quotient realizing the line would
therefore realize this span, which is impossible.
The test concerns a single quotient and makes no assertion
of nonalgebraicity.
\end{proof}

\section{Integral descent through a cyclic tensor on a Hermitian variety}\label{cycles23:sec}
The two orbit lengths in Example~\ref{nr22:mixed} are one and
three. Choosing a pairing costs a factor of three. We now
construct a four-entry cycle whose class survives modulo three
in the quotient by cyclic transfers. The same construction at
every odd coefficient prime $\ell$ uses $\ell+1$ entries.
Composition of the resulting correspondences treats arbitrary
powers of $\ell$.

\subsection{Two invariant cycles and their pairing}
Let $p$ and $\ell$ be distinct primes, $\ell$ odd. Set
$d=\operatorname{ord}_\ell(p)$ and $Q=p^d$. Choose
$\eta\in\mathbb F_{Q^2}^{\times}$ with $\eta^Q=-\eta$.
Let $C$ be the plane curve over $\mathbb F_{Q^2}$ given by
\[
                   y^Q z-yz^Q=\eta x^{Q+1}.
\]
It is smooth by the partial derivatives and has one point at
infinity. Over $\mathbb F_{Q^2}$ every $x$ gives $Q$ solutions
in the chart $z=1$, since $y\mapsto y^Q-y$ maps onto the
trace-zero subspace. There are $Q^3+1$ points. The genus is
$Q(Q-1)/2$, so the Weil bound and semisimplicity on degree
one \cite{fer21:tate} give Frobenius $-Q$ on
$V=H^1(\bar C,\Z_\ell)$. In particular Frobenius over any
finite field $K$ containing $\mathbb F_{Q^4}$ acts by the
positive integer $\sqrt{|K|}$.

Throughout, a tuple of degree-one entries of even length $n$
is placed in degree $n$ with twist $n/2$. To write coordinates
we may trivialize the Tate twist over the algebraic closure.
The twist is included when testing invariance. A change of
trivialization multiplies a generator by a unit.

\begin{lem}[A cyclic tensor with a unit coefficient]\label{cycles23:planes}
Let $n=\ell+1$ and $m=n/2$. There are two cycles of codimension
$m$ on $C^n$ over $\mathbb F_{Q^2}$, invariant as cycles under
cyclic permutation of the last $\ell$ factors, whose classes
lie in $V^{\otimes n}(m)$ and have intersection number $2Q^\ell$.
In any basis of $V$, the first class has a unit coefficient
at some word $(i,j,\ldots,j)$.
\end{lem}
\begin{proof}
Use the smooth $n$-dimensional hypersurface
\[
 X:\quad y^Q z-yz^Q=\eta\sum_{i=0}^{\ell}x_i^{Q+1}
                \quad\text{in }\mathbb P^{n+1}.
\]
As for $C$, the partial derivatives have no simultaneous
projective zero. We use linear spaces in the Hermitian
geometry studied in \cite[Theorem~1.1]{cycles23:shim}.
Here we need a pair stable under a specific permutation.

Fix a primitive $\ell$th root $\zeta\in\mathbb F_Q$ and set
\[
 v_j=(0,1,\zeta^j,\ldots,\zeta^{(\ell-1)j}),\qquad
 u_a=(a,1,\ldots,1).
\]
Choose distinct $a,a'\in\mathbb F_{Q^2}$ of norm $-\ell$ to
$\mathbb F_Q$. The norm is surjective and has $Q+1$ elements
in every nonzero fiber. With $b=(\ell-1)/2$, take
\[
 P=\langle u_a,v_1,\ldots,v_b\rangle,\qquad
 P'=\langle u_{a'},v_{-1},\ldots,v_{-b}\rangle .
\]
They are complementary by the Fourier basis on the last
$\ell$ coordinates and $a\ne a'$. Each is stable under the
cycle on these coordinates. For the form $\sum x_i^Q x_i'$,
the vectors $v_j,v_t$ pair to zero unless $j+t=0$ modulo
$\ell$. The vector $u_a$ is isotropic and pairs to zero
in both orders with each nonconstant Fourier vector.
The same holds for $u_{a'}$. Thus $P,P'$ are totally
isotropic.

For $D=P,P'$ and $c=0,1$, take the projective $m$-plane
$L_{D,c}$ given by $x\in D$ and $y=cz$. Set
$A_D=[L_{D,0}]-[L_{D,1}]$. For equal $c$ the two planes
meet transversely at $x=0$, $z=1$, $y=c$. Indeed the $x_i$
are local parameters and the tangent spaces are complementary.
For unequal $c$ the planes are disjoint. It follows that
$A_P\cdot A_{P'}=2$.

Let $\Gamma$ be the graph closure in $C^n\times X$ of
\[
       ((x_i,y_i))_{i=0}^{\ell}\longmapsto
          ((x_i)_{i=0}^{\ell},\ \textstyle\sum_i y_i)
\]
on the affine charts. On those charts this is finite
\'etale of degree $Q^{n-1}$, since one can solve the first
$n-1$ separate Artin--Schreier equations independently and the
last $y_i$ is then forced. There are no extra points of the
graph over $X^\circ=X\cap\{z\ne0\}$. Indeed the affine graph
is finite over $X^\circ$, and the product
$C^n\times X^\circ$ is separated over $X^\circ$.
Its inclusion into that product is therefore proper.
Over the product of the affine curves the ordinary graph
is also closed, by separatedness of $X$.

We verify that the graph closure creates no error in the
pairing. Let $\tau_t$ be translation $y\mapsto y+tz$ for
$t\in\mathbb F_Q$, and use the self-adjoint projector
\[
        e=1-Q^{-1}\sum_{t\in\mathbb F_Q}\tau_t
\]
on $X$. It fixes both differences $A_D$. The translations
fix the boundary $X\setminus X^\circ$ pointwise. As
correspondences with $\Z_\ell$ coefficients,
\[
              e\,\Gamma\,{}^t\Gamma\,e=Q^{n-1}e.
\]
Indeed on $X^\circ\times X^\circ$ the composite before
projection is $Q^{n-1}$ times the diagonal by finite
\'etale push-pull. The localization sequence for Chow groups
\cite[\S1.8]{FultonFive} represents the difference by cycles
supported on the boundary in at least one factor. Each
irreducible such cycle is fixed by every translation in
that factor, so is killed by projection on that side.
This also proves the identity on cohomology.

Consequently the transposed graph images of the two
differences pair to $2Q^{n-1}$. Translation in any one curve
slot intertwines through the graph with translation on $X$.
Thus the two images lie in the augmentation summand in
every single slot. Degree zero and degree two of the curve
are translation-invariant, so the indicated summand is
contained in $V^{\otimes n}(m)$. To obtain representatives
invariant as cycles take the closures of the affine pullbacks
of the two differences and apply the augmentation projector
in each slot. Their classes are the graph images. In fact
the restriction of each graph image to the product of the
affine curves is the stated pullback. A difference at infinity
is supported at the unique point at infinity in at least one
slot and is killed by its projector. All these representatives
are invariant under the required permutation, including the
product of the commuting projectors.

On the degree-one slots an $\ell$-cycle has Koszul sign
$(-1)^{\ell-1}=1$. On basis words the nonconstant tails have
orbit size $\ell$. If all constant-tail coefficients of the
first class were divisible by $\ell$, its reduction would be
a sum of cyclic transfers of words. Each transfer pairs to
zero modulo $\ell$ with the second invariant class, contrary
to $2Q^\ell\ne0\bmod\ell$. This proves the assertion.
\end{proof}

\subsection{Passing to a cyclic extension and iterating}
For a finite extension $L/K$ let $R_{L/K}$ denote Weil
restriction. In a product with $R_{L/K}C_L$ we order its
geometric factors by successive powers of Frobenius. For a
finite free unramified coefficient extension $W$ of $\Z_\ell$
put $V_W=V\otimes_{\Z_\ell} W$. Galois acts trivially on
the coefficient ring.

\begin{lem}[One entry and a full orbit]\label{cycles23:tower}
Suppose $\mathbb F_{Q^4}\subseteq K$ and $K$ is finite. Let
$K_h/K$ have degree $h=\ell^j$ with $j\ge0$. For arbitrary
$u,v\in V_W$ the class
\[
          u\otimes v^{\otimes h}\quad\text{on}\quad
                    C\times R_{K_h/K}C_{K_h},
\]
with its twist $(h+1)/2$, is represented over $K$ with
coefficients in $W$.
\end{lem}
\begin{proof}
We use ordinary correspondences on the first curve and
exterior products of conjugate correspondences on the Weil
restriction. More explicitly, an algebraic correspondence
over $L$ on two smooth projective varieties over $L$ gives
one on the respective restrictions by taking its exterior
product over the embeddings of $L$ into $\bar K$. The
product descends before taking rational equivalence as in
Lemma~\ref{nr22:norm} and
\cite[Lemma~2.1 and Proposition~2.5]{nr22:kar}. For the
coefficient extension, expand the product of finite sums of
irreducible cycles before taking rational equivalence.
On each orbit of components the coefficient is constant.
The orbit sum is the base change of one cycle downstairs
with multiplicity one by separability. This applies also
to the twisted descent datum on a split product whenever
the given representative is invariant as a cycle. On geometric degree-one slots, for maps of
degree zero the action is the tensor product of the conjugate
maps. The same procedure applies to cycles with no input.
No division by the extension degree occurs.

Every $W$-linear endomorphism of $V_W$ is realized on
degree one over $K$. Indeed Frobenius is scalar, so this
follows from the integral homomorphism theorem of Tate
\cite{fer21:tate}, after extension of coefficients, using
the Jacobian with its principal polarization and the
Abel map at infinity. The corresponding cycle on the
product of two curves is a divisor, by the Poincar\'e
construction in Proposition~\ref{fer21:descent}. The same
construction represents any tensor in $V_W^{\otimes2}(1)$
over $K$, proving the case $j=0$.

For $j=1$ the two representatives of Lemma~\ref{cycles23:planes}
descend to $C\times R_{K_\ell/K} C_{K_\ell}$. Indeed they
are defined over $K$ on the split product and invariant as
cycles under the cyclic permutation added by the descent
datum. On the first class apply a rank-one map picking out
the index $i$ in that lemma and sending its basis vector to
$u$. In every remaining slot pick out $j'$ and send its
vector to $v$, where $(i,j',\ldots,j')$ has unit coefficient.
The same map on the latter slots is realized by the exterior
product construction from $K_\ell$ since it is already
realizable over $K$. Divide by the unit coefficient to get
the assertion.

For the induction, suppose it holds for $h$. Choose
$w,w'\in V_W$ with unit Poincar\'e pairing. Start with the
class $u\otimes w^{\otimes h}$ over $K$. Over $K_h$ use
the one-step case from $K_{h\ell}/K_h$ with first entry $w'$
and $\ell$ entries $v$. Take the exterior product over the
$h$ embeddings of $K_h$ and descend. The target of this
second cycle is
\[
             R_{K_h/K} C_{K_h}\ \times\
             R_{K_{h\ell}/K} C_{K_{h\ell}}
\]
by transitivity. In the geometric tensor all first entries
are $w'$ and all remaining entries are $v$, since Frobenius
is scalar and the twist cancels its action on each whole
block. Multiply the two cycles on the product with the
common middle variety and integrate over that variety.
The coefficient changes by a sign and the $h$th power of
the unit pairing. The resulting codimension is
\[
          (h+1)/2+h(\ell+1)/2-h=(h\ell+1)/2 .
\]
Scaling by a unit completes the induction.
\end{proof}

We spell out how to apply the construction to a pair of
orbits. Let $F$ be geometric Frobenius over $K$ and put
$t=\sqrt{|K|}$. An entry in the following statement lies
in the geometric first cohomology of a curve with a rational
base point, or of an abelian variety, with coefficients in $W$.

\begin{prop}[Pairing unequal lengths]\label{cycles23:pair}
Assume $\mathbb F_{Q^4}\subseteq K$. For two entries $u,v$
on varieties $A,B$ over $K$ let $a,b$ be powers of $\ell$
with $a\le b$, and suppose
\[
                     F^a u=t^a u,\qquad F^b v=t^b v.
\]
Then on $R_{K_a/K}A_{K_a}\times R_{K_b/K}B_{K_b}$ the class
\[
       \left(\bigotimes_{i=0}^{a-1}t^{-i}F^i u\right)
       \otimes
       \left(\bigotimes_{i=0}^{b-1}t^{-i}F^i v\right),
       \qquad\text{twisted by }(a+b)/2,
\]
has an algebraic representative over $K$. Pulling back along
the natural diagonal maps from $A$ and $B$ gives the
corresponding cup products, also on a single variety if
$A=B$.
\end{prop}
\begin{proof}
First let $a=1$. Over $K$ a map on first cohomology from $V_W$ to
$H^1(\bar A,W)$ sending one basis vector to $u$ and the
others to zero commutes with Frobenius. It is realized by a
correspondence of codimension one on $C\times A$. Indeed
Tate's theorem identifies the required homomorphism on
degree one with a homomorphism from $A$ (or its Jacobian)
to the Jacobian of $C$, with coefficients in $W$. Use the
Poincar\'e divisor and, if necessary, the Abel map on $A$.
The same reasoning over $K_b$ gives a map to $v$ from a
basis vector of $V_W$. Apply these maps to the corresponding
basis tensor of Lemma~\ref{cycles23:tower}, taking the exterior
product of the conjugates of the second correspondence. On a
conjugate slot the map is $F^i$ on the output composed with
the original map and $F^{-i}$ on the input. This supplies
exactly $t^{-i}F^iv$ on that slot.

For general $a$, work first over $K_a$, where Frobenius is
$F^a$, and use the case just proved with lengths $1,b/a$.
Take the exterior product over the $a$ embeddings and descend.
Transitivity of Weil restriction gives the two factors in
the statement. The second set of indices is
$i+aj$, $0\le i<a$, $0\le j<b/a$, so each index occurs
once. The power of $t^{-1}$ on conjugating a block is the
one supplied by its twist. Reordering introduces at most a
global sign, which can be removed. Pullback along diagonals
is compatible with cycle classes, giving the final assertion.
\end{proof}

\subsection{The ground-field conclusion}
We now remove the factor attached to the length of a cyclic
matching. The matching calculation itself is unchanged. The
new cycles are obtained from the invariant planes by
correspondences on the entire orbit.

\begin{proof}[Proof of Theorem~\ref{cycles23:main}]
Use the reduction of Section~\ref{nr22:sec} to a single
nonzero component of a fixed class over its stabilizer
field $k_e$. Extend this field by a degree prime to $\ell$
to undo the diagonal twists and arrange that all label
orbit lengths are powers of $\ell$. For composite degrees
in Corollary~\ref{fer22:herm} this uses exactly the same
root extractions, one prime at a time. For a label $\alpha$ in dimension $N$ at such a composite degree $m$ use the effective order $s=m/\gcd(m,\alpha_0,\ldots,\alpha_{N+1})$.
Its orbit length is the order of the current field size
modulo $s$, since the entries of the divided label generate
$\Z/s$ together. Each such $s>1$ still admits a power of
$p$ congruent to $-1$.
On a curve slot of conductor $s$, the coordinate power
map identifies its line with one at level $s$ by
correspondences of unit degree. In a Jacobian this is a
statement about degree one, so it follows from the curve
map on first cohomology. Each complete orbit in one
Jacobian uses a single such conductor. On ordered slots
the effective order already splits, and the triangle
construction of Section~\ref{fer21:sec} replaces each
primitive hypersurface label with curve slots over the
current field.

At prime-power levels of odd residue order, take the
generators of Lemma~\ref{nr22:odd}. The added Hermitian
factors have zero centered valuations and do not affect
that lemma, as in Corollary~\ref{fer22:herm}. All these
removed blocks have even degree. For the remaining entries,
write $f=\operatorname{ord}_s(p)$ at the effective order,
and over a field of size $p^D$ put $g=\gcd(f,D)$ and
$h=f/g$. Then $h$ is the orbit length and
\[
                   F^h=(-1)^{D/g}p^{Dh/2}
\]
on the degree-one line, by the Hermitian domination in
Section~\ref{fer21:sec}.

If $\ell=2$, each orbit of length greater than one has
even length and contains its negative halfway around. This
last assertion follows from the unique involution inside
$\langle p\bmod s\rangle$, which is $-1$ by hypothesis.
Lemma~\ref{nr22:even} therefore applies unchanged. All
remaining lengths are one and Proposition~\ref{nr22:pairs}
applies by its sign count.

Suppose $\ell$ is odd. Adjoin $\mathbb F_{Q^4}$, and then
take a further quadratic extension. Both degrees are prime
to $\ell$ since $d\mid\ell-1$. Denote the final field by
$K$. The orbit lengths, already powers of $\ell$, do
not change. The last quadratic extension squares each
scalar of the corresponding power of Frobenius, so over
$K$ every remaining entry of orbit length $h$ satisfies
$F^h=t^h$ with $t=\sqrt{|K|}$. The number of entries
remaining is even, and every orbit has odd length.
Consequently the number of orbits is even.

Pair these orbits in any order, regardless of length.
On each choose a basis of the first line and transport
it by $t^{-1}F$. This gives a basis in every slot since
$t$ is a unit. Proposition~\ref{cycles23:pair} gives the
desired tensor for each pair. For a Jacobian use its
diagonal to multiply the entries in that copy. Wedges
involve distinct basis labels within a copy and introduce
no factorial. For ordered curve replacements keep separate
copies until contracting back to the original hypersurface.
Multiply by the removed generators. All maps have produced
units on the specified lines, giving a generator of the
chosen twisted line over $K$.

Scale to the prescribed component and push to $k_e$,
dividing only by the unit $[K:k_e]$. The trace to $k$
visits the distinct monomial lines in the original orbit
once each. Summing and descending the coefficients by
faithful flatness proves the theorem. The construction
applies after any finite extension of $k$.
\end{proof}

In Example~\ref{nr22:mixed} take $Q=4$. Passing from
$\mathbb F_{16}$ to $\mathbb F_{256}$ costs degree two.
On the chosen first line and on the three-entry orbit,
the relevant powers of Frobenius now act respectively by
$16$ and $16^3$. The pairing of Lemma~\ref{cycles23:planes}
is $2\cdot4^3=128$, a unit at three. One use of
Proposition~\ref{cycles23:pair} and the divided quadratic
trace give the original class. The order of that class
modulo algebraic cycles is one even though the minimum
for a choice of matchings in Example~\ref{nr22:mixed}
is three.

In Example~\ref{obs23:seven},
take $Q=7$. The field $\mathbb F_{7^4}$ already contains
$\mathbb F_{Q^4}$. The quadratic extension kills both negative
signs, and the intersection number $2\cdot7^3$ is a unit
at three. The same construction works although the
determinant fails the test for a single abelian quotient.

The argument also has a formulation with no diagonal
equations. In this formulation the lattice condition is
essential to the proof, since a decomposition over the
fraction field alone would not give basis wedges.

\begin{cor}[Monomial supersingular lattices]\label{cycles23:mono}
Let $\ell\ne p$ be odd and $A$ an abelian variety over
a finite field of characteristic $p$. Assume that, after
a finite extension of the ground field of degree prime
to $\ell$, geometric Frobenius permutes a decomposition
of $H^1(\bar A,W)$ into free rank-one direct summands for
a finite unramified extension $W$ of $\Z_\ell$. Suppose
all Frobenius eigenvalues divided by the square root of
the field size are roots of unity. Then integral Tate
surjectivity onto geometric invariants holds on every
power of $A$ in every codimension over the original
field and all finite extensions.
\end{cor}
\begin{proof}
Enlarge the field by degree prime to $\ell$ to contain
$\mathbb F_{Q^4}$ and reduce all permutation orbit lengths
to powers of $\ell$. On an orbit of length $h$, the scalar
of $(t^{-1}F)^h$ is a root of unity in $W^\times$. Its
order is prime to $\ell$ since the principal units of an
unramified extension at an odd prime are torsion free by
the $\ell$-adic logarithm. Kill all these orders by a
single prime-to-$\ell$ extension. For each orbit of
exterior monomials on the required power of $A$, pass
to its stabilizer field. When the field extension has
degree $e$, an entry orbit of length $h$ splits into
orbits of length $h/\gcd(h,e)$. The corresponding powers
of normalized Frobenius still act identically. Apply
Proposition~\ref{cycles23:pair} to pairs of such orbits
and proceed as in the theorem. Trace once along each
monomial orbit and use divided trace for the preliminary
prime-to-$\ell$ extension. The hypotheses persist after
every finite extension.
\end{proof}

\section{Integral Tate classes through a tensor quotient}\label{st23:sec}
A rational splitting into eigenspaces need not preserve the
index of the submodule generated by invariant tensors. We work
in a category of integral representations in which maps through
free modules vanish. A lattice of rank $\ell-1$ becomes an
invertible object with negative crossing. We calculate the
effect on alternating products and on two-site restrictions.

\subsection{The quotient and the crossing}
Take $R=\Z_\ell$, $\kappa=\mathbb F_\ell$, $G=\langle s\rangle$
of order the odd prime $\ell$, and $P=R[G]$. Let $T$ be the
trivial rank-one lattice and $S$ the augmentation ideal of $P$.
A lattice means a finite free $R$-module with $G$-action.
Every such lattice is a sum of $T,S,P$ by the cyclic
classification recalled in \cite[\S2]{st23:nebe}.
Indeed $S$ is isomorphic to $R[\zeta_\ell]$ as a module
by sending its module generator to $s-1$, since the annihilator
of $s-1$ is generated by $N=1+s+\cdots+s^{\ell-1}$.
For related additive calculations with integral representations
see \cite[\S2]{st23:adem}. We require the multiplication as well.

Identify two equivariant maps if their difference factors
through a finite free $P$-module. This is a tensor ideal.
For any lattice $B$, the diagonal action on $P\otimes_R B$
can be put on the first factor alone by sending $s^i\otimes b$
to $s^i\otimes s^{-i}b$. Write $\underline B$ for the image in
the quotient. For maps out of the unit we have
\[
   \underline{\operatorname{Hom}}(T,B)=B^G/NB.
\]
Indeed any map through $P$ sends $1$ to a norm, and each
norm factors this way. In particular the endomorphism ring
of the unit is $\kappa$.

\begin{lem}[The sign of the augmentation ideal]\label{st23:sign}
In the quotient $\underline S^{\otimes 2}\simeq\underline T$,
and interchange on this square is minus the identity.
For $0\le i<\ell$ the exterior projection induces
\[
         \underline S^{\otimes i}\simeq\underline{\bigwedge^i S}.
\]
The only nonzero exterior powers of $P$ in the quotient
are degrees zero and $\ell$, both isomorphic to the unit.
\end{lem}
\begin{proof}
Tensor the augmentation sequence by $S$. This gives a
surjection $P\otimes_R S\to S$ with kernel $S\otimes_R S$.
Multiplication by $s-1$ also gives a surjection $P\to S$
with kernel $RN\simeq T$. Their fiber product, projected
to either free source, splits since that source is projective.
Hence the kernels become isomorphic in the quotient.
The flip is therefore a scalar in $\kappa$. Its ordinary
trace on $S\otimes_R S$ is $\ell-1$. Trace modulo $\ell$
is well defined on the quotient, since the trace of a map
through a free module equals the trace of the reverse
composite on that free module. For a matrix over $P$ this
last trace is $\ell$ times the identity coefficient in the
sum of its diagonal entries. The identity of $S\otimes_R S$
has trace $(\ell-1)^2\equiv 1$, giving the scalar $-1$.

Every adjacent transposition acts by $-1$ on a tensor power
of $\underline S$. For $i<\ell$ the alternating sum divided
by $i!$ acts as the identity. The normalized alternating
inclusion is therefore inverse to the exterior projection.
In the exterior basis of $P$ every nonempty proper subset
of the regular orbit has trivial stabilizer. Each orbit
spans a free module by taking translates of a basis element,
signs included. The top wedge is fixed since the cycle has
odd length.
\end{proof}

\subsection{Multiplication and a two-site restriction}
To compare the two sites we must know which summands of the integral lattice survive multiplication. We keep the three module types separate until the restriction has been taken.

For a decomposition $M=T^a\oplus S^b\oplus P^c$ put
\[
       B(M)=\bigoplus_{d\ {\rm even}}
       (\bigwedge^d M)^G/N(\bigwedge^d M).
\]
The norm images form an ideal among invariants by the
projection formula. Multidegrees refer to individual summands.

\begin{prop}[Residual generators]\label{st23:gens}
A multidegree of $B(M)$ contributes one dimension over
$\kappa$ exactly under the following conditions.
\begin{enumerate}
\item Each $P$ contributes degree $0$ or $\ell$.
\item Each $T$ contributes $0$ or $1$, and the number
of occupied $T$ and $P$ summands together is even.
\item Each $S$ contributes any degree from $0$ to $\ell-1$,
and the sum of those degrees is even.
\end{enumerate}
All other multidegrees contribute zero. The algebra is
generated by degree-two invariants, by a trivial entry
paired with the top wedge of a regular summand, and by
pairs of regular top wedges.
\end{prop}
\begin{proof}
Decompose the exterior algebra of a direct sum as the graded
tensor product of exterior algebras. By Lemma~\ref{st23:sign}
each surviving multidegree becomes the unit or $\underline S$
according to the total parity on the $S$ factors. Since
$S^G=0$, only the unit contributes. Even total cohomological
degree then gives the other parity condition.

A generator of the maps from the unit to a pair
$\underline S\otimes\underline S$ is represented by an
integral invariant by the quotient formula. It is an
isomorphism in the quotient. If both entries belong to
one copy, use also the exterior projection. Pair all the
$S$ entries of the multidegree arbitrarily in this way.
The product maps the unit isomorphically to the desired
component. Reordering is invertible and the exterior
projection on each copy is invertible there by the lemma
since its total degree is less than $\ell$. The remaining
occupied summands are units which can be paired in any
order. Their products generate for the same reason.
\end{proof}

Let $B_+$ be the positive-degree part. At degree $\ell+1$
the indecomposable quotient $B_+/B_+^2$ is exactly
$\kappa^a\otimes_\kappa\kappa^c$. A mixed multidegree
cannot split into two positive allowed multidegrees, and
all other possibilities in that degree are products by
Proposition~\ref{st23:gens}. This space carries the two-site
restriction of tensors. On $T^a$ allow arbitrary matrices
over $R$, and on $P^c$ allow matrices over $R$ acting
identically in each position of the regular orbit.
Matrices may be rectangular when multiplicities differ.

\begin{prop}[Exact local cost]\label{st23:rank}
The actions on the two sites of the mixed quotient are
all pairs of linear maps over $\kappa$. A state of
matrix rank $r$ is obtainable from one of rank $s$ by
such a restriction exactly when $r\le s$. The least number
of direct summands of a rank-one state needed to obtain
a state of rank $r$ is $r$. Tensoring both states by
the same nonzero matrix cannot lower this cost.
\end{prop}
\begin{proof}
On the first site the action is reduction. For a column
$(b_j)$ on the second, take the wedge of the $\ell$
transformed entries. In the quotient only terms concentrated
in a single target summand survive. Their coefficients are
$b_j^\ell\equiv b_j\bmod\ell$. This gives every local map
by lifting its entries. Matrix rank cannot increase under
left and right multiplication. Conversely row and column
operations put a rank-$s$ matrix in an identity block of
size $s$, which projects to every smaller identity block.
Direct sum adds ranks and sitewise tensor product multiplies
them, proving the last assertions.
\end{proof}

\subsection{Application to supersingular abelian varieties}
We pass from the geometric cycles already constructed to
arbitrary integral lattices when the normalized order has at
most one factor of $\ell$.

\begin{proof}[Proof of Theorem~\ref{st23:main}]
Fix a power of $A$ and a finite ground field extension.
By an extension of degree prime to $\ell$ we may suppose that
the field $K$ contains $\mathbb F_{Q^4}$ of
Section~\ref{cycles23:sec}, and that $U=F/\sqrt{|K|}$
has order dividing $\ell$. Indeed $4\operatorname{ord}_\ell(p)$
is prime to $\ell$. Remove the prime-to-$\ell$ parts of the
orders by one further extension. Semisimplicity follows from
Tate's theorem \cite{fer21:tate}. Write $M$ for the integral
first cohomology of this power with the action of $s$ given
by $U$. On even exterior degrees this action already accounts
for the Tate twist.

Over $K_\ell$ every normalized class is fixed. All even classes
there are algebraic since each basis wedge splits into
degree-two wedges and those are divisor classes by
Section~\ref{nr22:sec}. Hence every norm in the definition
of $B(M)$ is algebraic over $K$ by pushforward. It suffices
to represent the generators of Proposition~\ref{st23:gens}.
The degree-two ones are again divisors over $K$. For a regular
summand take an orbit basis $v,Uv,\ldots,U^{\ell-1}v$.
Pairing its volume with a trivial entry or with the volume
of another regular summand gives the diagonal pullback in
Proposition~\ref{cycles23:pair} for lengths $(1,\ell)$ or
$(\ell,\ell)$. These classes are algebraic, as required.
The divided trace removes the preliminary extension. Taking
direct sums does not increase the normalized order.

For the sufficient dimension bound, pass to a square field
by an extension of degree two. This does not alter the
$\ell$-part of any order. The normalized characteristic
polynomial is now rational. A primitive root of order
divisible by $\ell^2$ would have degree at least
$\ell(\ell-1)$ over $\Q$, exceeding the dimension of first
cohomology before taking powers.

Finally take the two Jacobians over $\mathbb F_{16}$ in
Example~\ref{nr22:mixed}. Use $U=-F/4$, which has the same
action on the even exterior degrees as $F/4$. The first
Jacobian has rank twelve in degree one and $U=1$. The
second has rank $132$ with $U^3=1$. Its character lines over
$W$ form $44$ three-cycles, each giving a free regular module
by translating a basis vector. Over $R=\Z_3$ the second
lattice is itself free over $P$. Reduce modulo $(3,s-1)$.
Its dimension is $44$ by base change. Lift a basis to
generators by Nakayama's lemma, since $P$ is local with
that maximal ideal by reduction modulo three. The resulting
surjection $P^{44}\to M_{\rm second}$ is an isomorphism by
equality of $R$-ranks. Thus $(a,b,c)=(12,0,44)$.
In degree four, products in $B_+^2$ are precisely products
of degree-two classes. The mixed quotient has dimension
$12\cdot44=528$, proving the final assertion.
\end{proof}

The sign calculation enters the surjectivity argument for
nonpermutation lattices. The rank calculation concerns the
specified local operations on the quotient. Neither step by
itself constructs the invariant planes of
Lemma~\ref{cycles23:planes}.

\section{Integral descent at the prime two}\label{arb24:sec}
For an odd coefficient prime a regular orbit has invariant
top exterior power after normalization. A two-element orbit
instead contributes a negative sign. This leads to two
possible kinds of residual classes in codimension two. Each
can be represented using the determinant of an abelian surface,
even when the eigenvalues on degree one do not belong to
$\Q_2$.

\subsection{A decomposition without dividing the Frobenius by a square root}
Write $R=\Z_2$, and let $M$ be a finite free $R$-module with
an operator $F$ satisfying $F^2=q$ for an odd integer
$q$. A block $P$ denotes a free rank-two summand with basis
$v,Fv$. In such a basis $F$ exchanges the entries up to a
unit.

\begin{lem}[The remaining summand]\label{arb24:split}
There is a decomposition into $F$-stable direct summands
\[
                M=P_1\oplus\cdots\oplus P_c\oplus L,\qquad
                c=\operatorname{rank}_{\mathbb F_2}
                          ((F-1)\bmod 2),
\]
where each $P_i$ is a block as above and $F=1$ modulo two
on $L$. If $L\ne0$, then $q\equiv1\bmod4$. Either $L$ is
a sum of eigenlines over $R$ or it is free over the
unramified quadratic extension of $R$, with $F$ acting
by a scalar in this extension.
\end{lem}
\begin{proof}
When the reduction of $F$ differs from the identity, choose
$v$ with $Fv\ne v$ modulo two. Since the reduction of $F$
is invertible, these two vectors are linearly independent
over $\mathbb F_2$. Choose $a\in M^\vee$ with
$a(v)=1$ and $a(Fv)=0$. The map
\[
          x\longmapsto a(x)v+q^{-1}a(Fx)Fv
\]
is an equivariant retraction onto their span. Iterating gives
the decomposition and the rank formula, since each block
contributes rank one modulo two.

On $L$ write $F=1+2B$. Then $q-1$ acts as $4(B+B^2)$,
proving the congruence when $L\ne0$. In this case
$D=(1+F)/2$ satisfies
\[
                    D^2-D+(1-q)/4=0.
\]
The polynomial is separable modulo two. If $q\equiv1\bmod8$
it has two distinct roots modulo two, which lift to roots in
$R$ with unit difference. The idempotents for $D$ split $L$
into the two eigenspaces, each free over $R$. If
$q\equiv5\bmod8$, the polynomial is irreducible modulo two.
The ring $W$ obtained by adjoining a root $\omega$ is the
unramified quadratic extension of $R$. The action of $\omega$
by $D$ makes $L$ a torsion-free finite $W$-module, as one sees
after inverting two. Thus it is free and $F$ acts by
$2\omega-1$.
\end{proof}

\subsection{Transfers, signs and saturation}
Now $M=H^1(\bar A,R)$ for an abelian variety over $k$,
$q=|k|$ is odd, and $F$ is geometric Frobenius. Assume for
the moment that $F^2=q$ on $M$. Put $E_d=\bigwedge^{2d}M(d)$,
with the twist applied to the entire exterior power. The
action $s$ of Frobenius on $E_d$ is an involution. We use
the graded algebra
\[
       B_2(M)=\bigoplus_{d\ge0}
                  E_d^{s=1}/(1+s)E_d.
\]
The transfer images form an ideal in the invariants by the
projection formula. The quotient is annihilated by two. Over
the quadratic extension $k_2$ all $E_d$ are fixed. Every
basis wedge there is a product of degree-two classes and
these are divisor classes by Section~\ref{nr22:sec}. Thus
$(1+s)E_d$ consists of algebraic classes over $k$, represented
by transfers of products of divisors over $k_2$.

\begin{prop}[Generation in degrees two and four]\label{arb24:gen}
Let $m_\pm$ be the multiplicities of the two roots
$\pm\sqrt q$ on $M\otimes_R\overline{\Q}_2$ in either order,
and put $a_\pm=m_\pm-c$. In $B_2(M)$ the divisor classes
and the saturated determinants of four-dimensional
$F$-subspaces with polynomial $(T^2-q)^2$ generate the algebra.
Moreover,
\[
    \dim_{\mathbb F_2}
       \frac{E_2^{s=1}}{(E_1^{s=1}\cdot E_1^{s=1})+(1+s)E_2}
       =\binom c2+a_+a_-c ,
\]
where the product denotes the submodule spanned by products.
\end{prop}
\begin{proof}
Use Lemma~\ref{arb24:split}. For the coefficient ring use $R$
if $L$ splits or is zero, and $W$ otherwise. Denote this ring
by $R'$. Extension to $R'$ is faithfully flat and commutes
with kernels, transfer images and spans of products. In
particular dimensions over the residue field after extension
give dimensions over $\mathbb F_2$ before extension.

Choose a basis of $L\otimes_R R'$ of eigenvectors with
$a_+$ positive and $a_-$ negative choices of root, using an
arbitrary labeling of the roots. If $L=0$ no square root
in $R'$ is required. Complete this basis by $v_i,Fv_i$ in
each $P_i$. An exterior monomial containing just one entry
from some $P_i$ is exchanged with a distinct monomial up
to a unit by $s$. The invariants on that pair are transfers,
as is seen in the basis $w,sw$ for its span. Every remaining
monomial uses only complete blocks and eigenlines.
Each complete block has determinant $-q$. Let $j$ be the
number of such blocks and $b_\pm$ the two counts of
eigenlines in the monomial. Then $b_++b_-$ is even, and
the twisted scalar is $(-1)^{j+b_-}$. A negative scalar gives
no invariant over $R'$, and a positive scalar gives one
residue dimension modulo transfers. Consequently the surviving
monomials are exactly those with
\[
                         b_+\equiv b_-\equiv j\pmod2 .
\]
They factor into pairs of like eigenlines, pairs of complete
blocks, and at most one triple consisting of an eigenline
of each sign and a complete block. The first factors are
divisors after extending coefficients. In degree four the
last two types cannot factor into two surviving degree-two
monomials. Their respective counts are $\binom c2$ and
$a_+a_-c$, which proves the formula.

It remains to realize these last two types by determinants
defined over $\Q_2$. The sum of two complete blocks already
has the required polynomial. The same holds for a block
and two opposite eigenlines when the lines are defined over
$R$. Each such integral direct summand equals the intersection
of its rational span with $M$.

Suppose that $L$ is free over the quadratic ring $W$. Write
$\sigma$ for its nontrivial automorphism. Fix a $W$-basis of
$L$ of size $b$. Under
\[
        L\otimes_R W \simeq W^b\oplus W^b
\]
the two terms are the eigenspaces given by the embeddings
$1,\sigma$ of the first coefficient ring. For any vector
$u\in W^b$ with a unit coordinate, the line $Wu$ inside
$L$ is an $R$-direct summand of rank two. After coefficient
extension its determinant is generated by the wedge of
$(u,0)$ with $(0,\sigma u)$. Indeed the two vectors $u$ and
$\omega u$ over $R$ give this generator up to the unit
$\sigma\omega-\omega$.

These wedges span the entire mixed term over $W$. In tensor
notation they are $u\otimes\sigma u$. Taking $u=e_i$ gives
the diagonal entries. For $i\ne j$ take $e_i+e_j$ and
$e_i+\omega e_j$, and subtract the already available
diagonal terms. The two off-diagonal coefficient rows are
$(1,1)$ and $(\sigma\omega,\omega)$, of unit determinant.
Thus each mixed term paired with a complete block is a
linear combination of determinants of $Wu\oplus P_i$
after extension of coefficients. Each of these summands
was defined over $R$ and has rational polynomial
$(T^2-q)^2$. Faithful flatness proves generation over $R$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{arb24:main}]
For $F^2=q$ the polynomial $(T^2-q)^2$ occurs on an abelian
surface over $k$ by the Honda--Tate criterion of
Section~\ref{obs23:sec}. Indeed both real roots occur twice
and every local irreducible factor at the characteristic has
multiplicity two, with all root valuations equal to half
the valuation of $q$. The Frobenius modules with this
polynomial are semisimple here. Hence
Lemma~\ref{obs23:sat} realizes every saturated determinant in
Proposition~\ref{arb24:gen} by an integral cycle class.
Together with the divisors and the transfers this proves
surjectivity. The same argument applies on every power.

For the general hypothesis, first take any finite extension
of the given field. Normalized eigenvalues are raised to
the corresponding power. One further extension of odd degree
kills all odd parts of their orders. Over the resulting field
of size $q'$ the eigenvalues are $\pm\sqrt{q'}$. By
semisimplicity of Frobenius \cite{fer21:tate} its square
is $q'$ on the integral lattice. Pushforward of a representing
cycle after this extension and division by its odd degree
give the required class over the chosen field.

For the example take a surface $B$ over $\mathbb F_5$ with
polynomial $(T^2-5)^2$, as above. Its normalized eigenvalues
are signs, so it is supersingular. In its rational first
cohomology choose a lattice of type $P\oplus W$, where
$P$ has basis $v,Fv$ and $W=\Z_2[(1+\sqrt5)/2]$ carries
multiplication by $\sqrt5$. This is possible because the
rational module consists of two copies of the quadratic
field $\Q_2(\sqrt5)$. Multiply the lattice by a power of two
to make it a finite-index sublattice of $H^1(\bar B,\Z_2)$.
It is the pullback of the integral first cohomology of an
isogenous surface $A$ over $\mathbb F_5$. Indeed its dual
is a Frobenius-stable overlattice of $T_2 B$, and the quotient
by $T_2 B$ is a finite subgroup of
$(T_2 B\otimes\Q_2)/T_2 B=B[2^\infty](\bar k)$. It defines
an \'etale subgroup over the ground field. Quotienting $B$
by it realizes the overlattice on Tate modules, since the
map on rational Tate modules identifies the kernel on
$2$-primary torsion with the quotient of the two lattices.
Dualizing gives the assertion. On $A^n$ we have
$c=a_+=a_-=n$. Proposition~\ref{arb24:gen} gives the stated
dimension.
\end{proof}

In the last example even allowing additive transfers of
products of divisors from every finite extension gives the
same quotient. From extensions of odd degree the invariant
divisor lattice is unchanged. Every extension of even degree
factors through the quadratic extension, over which all
degree-four classes are products of divisors in the sense
of their linear span. The determinant classes therefore
supply information beyond these additive transfers.

\section{One-cycles and the Jacobian index over a finite field}\label{arb24jac:sec}
Scavia and Suzuki \cite[Corollary~1.3 and Theorems~5.2--5.3]{arb24jac:ss}
connect the integral cycle map for one-cycles to the direct
summand property for products of Jacobians. Over an algebraically
closed field the calculation in \cite[Proposition~7.5]{arb24jac:al}
gives a bound supported at the characteristic in the supersingular
case. A factorization over an algebraic closure need not be defined
over the original finite field. We use integral descent to obtain
the same bound over that field for isotypic supersingular varieties,
and give a bound for mixed products. Chen \cite[\S1.1]{fer22:chen} announces a more general
result for one-cycles at primes different from the characteristic,
using an input on divisors on surfaces. Our proof for the
isotypic family does not require that announcement or its
surface input. The higher-codimension statement is separate
from the one-cycle consequence. We first examine higher
orders at two.

We spell out the dependency on cyclotomic descent. Theorem~C
of \cite{series6} uses the conjugate product, the unequal-orbit
construction and the prime-order calculation of
Sections~\ref{nr22:sec}--\ref{st23:sec} here. Those arguments
are complete before the present section. In particular, none
of the Jacobian factorizations below is needed to deduce the
cyclotomic result we shall apply at odd primes.

\subsection{The common order at two}
For a supersingular abelian variety over $k$ of cardinality $q$
write $u_\ell(\alpha)$ for the exponent of $\ell$ in the
order of $\alpha/\sqrt q$, for an eigenvalue $\alpha$ of
geometric Frobenius $F$ on first cohomology. Denote the
extension of $k$ of degree $j$ by $k_j$.

\begin{prop}[Negative scalar powers]\label{arb24jac:neg}
Suppose $q$ is odd and all $u_2(\alpha)$ have the same value
$r\ge2$. Then integral Tate surjectivity at two holds for
one-cycles on every power over every finite extension. It
holds in all codimensions under either of the further
conditions $r\ge3$ or $q\equiv1\bmod4$.
\end{prop}
\begin{proof}
After any finite extension of degree $d$ the common exponent
becomes $\max(r-v_2(d),0)$. Exponents at most one are covered
by Theorem~\ref{arb24:main}. If $r\ge3$ and the new exponent
is two, the new cardinality is a square. We can thus prove
the assertion over the current field, still writing $r,q$
for its exponent and cardinality. A further extension of odd
degree removes all odd parts of the normalized orders and
preserves $q$ modulo four. We can return by divided trace.
On the first cohomology lattice $M$ over $\Z_2$ of the
chosen power, semisimplicity now gives
\[
                       F^h=-q^{h/2},\qquad h=2^{r-1}.
\]

For $r\ge3$ the polynomial $T^h+q^{h/2}$ is Eisenstein at
two after replacing $T$ by $1+T$. Its nonleading
coefficients are even and $1+q^{h/2}\equiv2\bmod4$.
The resulting order is a discrete valuation ring. The
lattice $M$ is torsion-free over this ring. Indeed after
tensoring with $\mathbb Q_2$ the ring becomes a field, and
$M$ injects into that scalar extension. Since $M$ is finite
over the discrete valuation ring, it is free. Expanding each
module generator in the power basis of the ring gives integral
blocks $v,Fv,\ldots,F^{h-1}v$.

When $r=2$ apply Lemma~\ref{arb24:split} with $-q$ in
place of $q$. Its proof works for any odd integer since it
uses only invertibility at two and the residue modulo eight.
If $q\equiv1\bmod4$, only the blocks $v,Fv$ occur. Thus
the same basis description applies with $h=2$.

For either block description take the orbit of a basis
monomial in an even exterior power with its Tate twist.
Let $e$ be the length of the orbit of its underlying set,
so $e\mid h$. For $e=h$, Frobenius over $k_h$ is scalar
on $M$ and every twisted even monomial is a product of
divisors there by Section~\ref{nr22:sec}. For $e<h$, the
entries of the monomial form full orbits of length $h/e$
under $F^e$ up to unit scalars. Choose one entry $x$ in
each such orbit. The class
\[
                     (x\wedge F^{h/2}x)(1)
\]
is fixed over $k_{h/2}$ since $F^h x=-q^{h/2}x$. Represent
it by a divisor over that field and use
Lemma~\ref{nr22:norm} down to $k_e$. The conjugate pairs
use every entry of the orbit once, giving its volume up
to a unit. Multiply over the occupied orbits. In both
cases, scaling to the desired component and tracing along
the $e$ distinct monomials supplies the required invariant
over $k$. This proves the all-codimension assertions.

It remains to treat $r=2$ and $q\equiv3\bmod4$ for one-cycles.
Again use Lemma~\ref{arb24:split} for $-q$ and split the
remaining summand over the indicated unramified ring if
necessary. The two roots $\pm\sqrt{-q}$ have equal multiplicity,
since the characteristic polynomial is rational and
$T^2+q$ is irreducible over $\Q$. Each two-entry block has
determinant $q$, so the numbers of remaining eigenlines
of the two types are also equal. For one-cycles a monomial
omits just two entries from a top wedge. If it partially
occupies any two-entry block, its orbit gives transfers
from $k_2$ as in Proposition~\ref{arb24:gen}, since $F^2$
is scalar on $M$. Otherwise it omits a complete block
or two eigenlines. In the latter case the omitted lines
must have opposite roots for the twisted monomial to be
invariant. Indeed the top wedge has twisted scalar one,
and the omitted pair must have determinant $q$. All
retained entries can therefore be paired into complete
blocks and opposite eigenlines. Each pair gives a divisor
class over $k$ after extending coefficients. Faithful
flatness removes this coefficient extension.
\end{proof}

\subsection{An integral multiplier for the ground field}
For a positive-dimensional abelian variety $A/k$ denote
by $s_k(A)$ the positive generator of the ideal of integers
$m$ such that $[m]_A$ factors over $k$ through a finite
product of Jacobians of smooth projective geometrically
integral curves with a $k$-point. Sums of factorizations use
the product of the two targets, and the argument below also
shows that the ideal is nonzero.

Suppose $A$ is supersingular, $\dim A=g$ and
$\operatorname{char} k=p$. For every $\ell\ne p$ write
$u_\ell=\max_\alpha u_\ell(\alpha)$. Set
\[
                        b_\ell=\max(u_\ell-1,0),
\]
with the following improvements.
\begin{enumerate}
\item Set $b_\ell=0$ if the $u_\ell(\alpha)$ are all equal.
\item For odd $\ell$, also set $b_\ell=0$ if the lattice
hypothesis of Theorem~C~\cite{series6} holds, with any
number of cyclotomic indices.
\end{enumerate}
Use $f=(2g-1)!$, or $f=(g-1)!$ if $A$ has a principal
polarization over $k$.

\begin{prop}[A bound with mixed orders]\label{arb24jac:index}
With the above notation,
\[
 s_k(A)\ \bigm|\ 
          p^{v_p(f)}\prod_{\ell\ne p}
               \ell^{\min\{b_\ell,v_\ell(f)\}}.
\]
\end{prop}
\begin{proof}
Put $X=A\times\widehat A$ and take $\theta$ to be the class
of the Poincar\'e bundle on $X$. In the principally polarized
alternative take $X=A$ and $\theta$ the principal polarization.
With $D=\dim X$ we have $f=(D-1)!$ and
$\deg(\theta^D/D!)=\pm1$, as in
\cite[proof of Theorem~5.2]{arb24jac:ss}. The class $\theta$
has a line bundle representative over $k$ by
Section~\ref{nr22:sec}.

The normalized orders on $\widehat A$ are the same as on
$A$. Over a square field the normalized operator on the
dual variety acts by the contragredient, by the Weil pairing.
Thus the lattice hypothesis above passes to $X$. Indeed
permutation lattices are self-dual, and the dual of a
cyclotomic lattice $D_j$ is again free of rank one over
the same cyclotomic discrete valuation ring, since its
minimal polynomial and its rank are unchanged.

For each $\ell\ne p$ the integral map for one-cycles on
$X$ is surjective over the extension of degree $\ell^{b_\ell}$.
With the initial value of $b_\ell$ this follows from
Theorems~\ref{st23:main} and~\ref{arb24:main}, since the new
normalized orders have $\ell$-part at most $\ell$. For the
first improvement use Proposition~\ref{arb24jac:neg} at two
when necessary and Theorem~C~\cite{series6} at odd primes.
For the second improvement use the complementary degree
bound in Theorem~C~\cite{series6}. Only two entries are
omitted and $2<1+\ell^\delta$.

Consider the rational one-cycle $\gamma=\theta^{D-1}/f$.
Its cohomology class is integral for every $\ell\ne p$.
Indeed after trivializing the twist and choosing an integral
basis of first cohomology, the coefficients of the divided
power of an alternating two-form are integral. In the
exterior expansion only disjoint pairs contribute and each
unordered selection occurs exactly $f$ times with the same
sign. Consequently $\ell^{b_\ell}\gamma$ has algebraic
class over $k$ with $\Z_\ell$ coefficients by pushforward
from the preceding extension.

For the passage to an integer multiplier let $N$ be the
image of integral one-cycles over $k$ under intersection
with geometric divisor classes, in
$\operatorname{Hom}(\operatorname{NS}(\bar X),\Z)$. This is
a finite free lattice. The vector of intersections of
$\gamma$ lies in $N\otimes\Q$ and becomes integral in $N$
after multiplication by $f$. At every $\ell\ne p$ it belongs
to $\ell^{-b_\ell}(N\otimes\Z_\ell)$ by compatibility
of the cycle class map with intersection and degree. Taking
coordinates in a basis of $N$ shows that the integer on
the right of the claimed bound multiplies this vector into
$N$. Thus for that integer $m$ an integral one-cycle over
$k$ represents $m\gamma$ modulo geometric numerical
equivalence.

We recall the multiplier in the construction of Scavia and
Suzuki \cite[Proposition~3.2(3) and proof of Proposition~3.4,
equations (3.1)--(3.3)]{arb24jac:ss}. Write the one-cycle
as a signed sum of images of curves with a rational point.
For the resulting product $J$ of Jacobians write $h:J\to X$
for the sum of the induced maps and $\lambda:J\to\widehat J$
for the product of their principal polarizations with the
corresponding signs. Their computation of the Matsusaka
endomorphism gives
\[
         h\lambda^{-1}\widehat h\,\phi_\theta
                      =[m\deg(\theta^D/D!)]_X,
\]
where $\phi_\theta:X\to\widehat X$ is the homomorphism of
$\theta$. Absorb the possible sign and restrict to the
direct factor $A$. This proves the claimed divisibility
without introducing a new denominator.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{arb24jac:main}]
For an isotypic variety the eigenvalues are conjugate over
$\Q$ up to multiplicities by Honda--Tate theory. Conjugation
of $\sqrt q$ can change its sign. Thus for every odd $\ell$
all $u_\ell(\alpha)$ are equal. At two they are either all
at most one or all equal to a common value at least two,
since negating a root of unity of order divisible by four
does not change its order. Raising the eigenvalues and the
chosen square root to the same positive power preserves
these alternatives. Theorem~C~\cite{series6} applies at
all odd primes away from $p$, and at two when $p\ne2$
we use Theorem~\ref{arb24:main} or
Proposition~\ref{arb24jac:neg}. Proposition~\ref{arb24jac:index}
now gives the factorization over every indicated field.
When the multiplier is one the factorization splits.
\end{proof}

This conclusion allows arbitrary powers of primes in the
normalized orders of an isotypic variety. The possible
factor at $p$ comes from an integral factorial bound. No
crystalline cycle class assertion at $p$ is needed.

\section{A fourth-power criterion and the dyadic cokernels}\label{dyad25:sec}
The exceptional case of Proposition~\ref{arb24jac:neg} arises
when $F^2=-q$ and $q\equiv3\pmod4$. The first missing
monomials consist of four eigenvectors of the same sign.
We compute the quotient by the known operations and separate
it from the actual cycle cokernel. An integral correspondence
made of divisor classes relates every remaining coordinate to
a power of a single elliptic curve over the prime field.

\subsection{The two signs}
Fix $p\equiv3\pmod4$. For the curve $E$ in
Theorem~\ref{dyad25:main} the cubic is separable. The
quadratic character of $x^3-x$ changes sign under
$x\mapsto-x$ away from its zeros. Thus $\#E(\mathbb F_p)=p+1$
and its Frobenius $F_p$ satisfies $F_p^2=-p$. In particular
$E$ is supersingular. The three nonzero points of order two
are rational, so $F_p$ is the identity modulo two on the
first cohomology lattice. Let $R=\Z_2$ and use $W=R$ if
$p\equiv7\pmod8$, and the unramified quadratic extension
ring of $R$ if $p\equiv3\pmod8$. Lemma~\ref{arb24:split}
applied with $-p$ gives a $W$-basis $e_+,e_-$ of
$H^1(\bar E,W)$ with eigenvalues $\lambda,-\lambda$,
where $\lambda^2=-p$. The labels can be exchanged. Each
sign occurs once by the trace. In the quadratic case we
can choose the vectors to be conjugate over $R$.

For an odd $f$ put $k=\mathbb F_q$, $q=p^f$.
The same basis over $k$ has eigenvalues
$\lambda^f,-\lambda^f$. Fix a generator of $W(1)$
and its tensor powers to write the wedges with their
indicated twists. Let $A/k$ have dimension $g$ and
$F^2=-q$ on its first cohomology. Write
\[
 t=\operatorname{rank}_{\mathbb F_2}((F-1)\bmod2),
 \qquad u=g-t .
\]
By Lemma~\ref{arb24:split} with $-q$ we may work over $W$
with $t$ blocks $v_i,Fv_i$ and $u$ eigenlines of each
sign. Indeed the roots of $T^2+q$ have equal multiplicity
by rationality of the Frobenius polynomial and each block
uses one of each. Every complete block has determinant $q$.
Write $M=H^1(\bar A,W)$, and for $0\le c\le g$ put
$U_c=\bigwedge^{2c} M(c)$ with Frobenius action $s$.
This action is an involution. By a transfer we mean the
image under $1+s$ of a class in $U_c$. All such classes
are represented by cycles over $k$ since over the quadratic
extension all twisted even classes are sums of products of
divisors, as in Section~\ref{arb24:sec}.

\begin{prop}[Surviving coordinates]\label{dyad25:survive}
Modulo transfers, the invariant space $U_c^{s=1}$ has a
basis over $W/2W$ consisting of monomials using $h$ complete
blocks, $a$ positive and $b$ negative eigenlines with
\[
            2h+a+b=2c,\qquad a-b\equiv0\pmod4 .
\]
In this basis the span of products of invariant divisors
is given by $a=b$. In degree four the quotient by these
products and transfers has dimension $2\binom u4$.
\end{prop}
\begin{proof}
Any monomial partially using a block is interchanged with
a distinct monomial up to a unit. In the orbit basis $w,sw$
the invariant line is the transfer of $w$. On the remaining
monomials the scalar is
$(-1)^{(a+b)/2+b}$, which is positive exactly for the
stated congruence. On a fixed line the transfer multiplies
by two. In degree two the surviving classes are complete
blocks and opposite pairs of eigenlines, all realized by
divisors after extending coefficients, by
Section~\ref{nr22:sec}. Transfers form an ideal among
invariants by the projection formula. Hence products of
divisors generate precisely the balanced coordinates.
In degree four an unbalanced coordinate uses four
distinct eigenlines of just one sign.
\end{proof}

\subsection{Testing algebraicity by one coordinate}
For $j\in\Z\setminus\{0\}$ put $m=4|j|$ and
$\varepsilon=\operatorname{sign}(j)$. Use the monomial
\[
           z_j=e_{\varepsilon}^{\boxtimes m}(m/2)
             \in H^m(\bar E^m,W(m/2)),
\]
where the notation means the exterior product of the
chosen degree-one vector on the $m$ distinct factors.
It is invariant even over $\mathbb F_p$. Let $J_p$ consist
of zero and the integers $j\ne0$ for which $z_j$ is the
class of a cycle on $E^m$ over $\mathbb F_p$ with
coefficients in $W$. Multiplication by a unit does not
alter this condition. The choice of which root to label
positive only changes the sign convention for $J_p$.

\begin{lem}[Extraction and insertion by divisors]\label{dyad25:extract}
Fix one of the monomials $w$ of
Proposition~\ref{dyad25:survive} with $a-b=4j\ne0$.
There are algebraic correspondences over $k$, with
coefficients in $W$, which on the indicated degrees act
as follows.
\begin{enumerate}
\item From $A$ to $E^m$ one can take the coefficient
of $w$ in the exterior basis and multiply it by $z_j$.
\item From $E^m$ to $A$ one can take the coefficient
of $z_j$ and multiply it by $w$.
\end{enumerate}
The correspondences are linear combinations of products of
divisors. In particular $w$ is algebraic over $k$ if and
only if $j\in J_p$.
\end{lem}
\begin{proof}
Write $w^*$ for the complementary basis monomial on $A$
with twist $g-c$, scaled so that its Poincar\'e pairing
with $w$ is one. The normalization is by a unit because
the exterior basis is integral and the top trace is
unimodular. Its pairing with every other basis monomial of
degree $2c$ is zero. It consists of complete blocks and
eigenlines with difference $-4j$. Hence in
$w^*\boxtimes z_j$ on $A\times E^m$ all eigenlines can
be paired with lines of the opposite sign, including pairs
across the two varieties. Each such pair and each complete
block, twisted by one, is fixed and is a divisor class
over $k$ with coefficients in $W$. Their product gives
the asserted correspondence up to a sign. Its action is
the stated coefficient functional by the projection formula.

Apply the same argument to $z_j^*\boxtimes w$ on
$E^m\times A$, where $z_j^*$ takes one opposite eigenline
in each factor. This proves both assertions on maps.
Algebraicity of $z_j$ over $k$ is equivalent to algebraicity
over $\mathbb F_p$ since $f$ is odd and the divided trace
returns $z_j$. This proves the last assertion.
\end{proof}

The additive structure of the possible degrees turns a local construction into a statement about all powers.

\begin{prop}[All degrees and all powers]\label{dyad25:exact}
The set $J_p$ is an additive submonoid of $\Z$. For
$p\equiv3\pmod8$ it is a subgroup. For every $A/k$
as above the group $D^c_2(A/k)$ is killed by two and has
dimension over $\mathbb F_2$ equal to
\[
   \sum_{\substack{2h+a+b=2c,\ a-b=4j\\j\in\Z\setminus J_p}}
             \binom th\binom ua\binom ub ,
\]
with binomial coefficients zero outside their ranges.
For $A^n$ replace $(t,u)$ by $(nt,nu)$.
\end{prop}
\begin{proof}
In the exterior product of two test monomials $z_i,z_j$
the difference is $4(i+j)$. For $i+j\ne0$ apply
Lemma~\ref{dyad25:extract} to the product on $E^{4|i|+4|j|}$.
This proves closure under addition. If $W/R$ is quadratic,
coefficient conjugation carries $z_j$ to $z_{-j}$ and
preserves the image of the cycle map, so the monoid is
a subgroup.

For any invariant $x$ one has $2x=(1+s)x$, hence the
cokernel is killed by two. Passing to $W$ is faithfully
flat and commutes with taking invariants and the cycle
image. The dimension over $W/2W$ after this extension
equals the original dimension over $\mathbb F_2$.
Every coordinate with index in $J_p$ is algebraic,
including the balanced ones. For any other index, if
an algebraic class has a unit coefficient at that
monomial, the first correspondence of
Lemma~\ref{dyad25:extract} and division by the unit
contradict its exclusion from $J_p$. This accounts
also for arbitrary linear combinations. Counting choices
of the three kinds of entries proves the formula.
Direct sums of first cohomology lattices give the power
assertion.
\end{proof}

\begin{proof}[Equivalence of (1) and (2) in Theorem~\ref{dyad25:main}]
For $E^4$ we have $t=0,u=4$. The only possible obstructions
in codimension two are the coordinates $z_1,z_{-1}$.
One can test each by asking for a codimension-two cycle
with a unit coefficient there. By the extraction lemma and
the proposition, passing both tests is equivalent to
$J_p=\Z$. In the quadratic coefficient case the tests are
conjugate. Thus the first assertion implies surjectivity in
every degree whenever $F^2=-q$ and $q\equiv3\pmod4$.

Take now any isotypic supersingular variety and any finite
extension of its ground field. As in the proof of
Theorem~\ref{arb24jac:main}, either all normalized orders
have two-part at most two, or their two-parts have a
common exponent $r\ge2$. In the first case use
Theorem~\ref{arb24:main}. In the second use
Proposition~\ref{arb24jac:neg} unless $r=2$ and the new
cardinality is three modulo four. In this exceptional case
an odd-degree extension removes the odd parts, giving
$F^2=-q$ with the updated cardinality $q$ still three
modulo four. The preceding argument applies, and divided
trace gives descent over the field under consideration.
The converse follows by taking the elliptic curve $E$ itself.
For $p\equiv1\pmod4$ the exceptional case never occurs.
\end{proof}

In particular $u\le3$ suffices for surjectivity in all
codimensions on the variety in question. This inequality
must be applied to each chosen power separately. If $u=0$
it persists on every power, including after odd extensions,
since $F^{2d+1}=(-q)^d F$ preserves the block types and
even extensions give scalar Frobenius. The formula for the
known divisor and transfer operations is unconditional.
It does not decide whether $1$ and $-1$ belong to $J_p$.

\subsection{Arithmetic cycles and the unramified group}
There is a second interpretation of the two remaining
coordinates. Here the base field matters in the target of
the cycle map as well as in the source. For any finite field
$k$ of characteristic $p$, write $G_k=\operatorname{Gal}(\bar k/k)$
and define $D^c_\ell(X/k)$ as in the introduction, replacing
two by any prime $\ell\ne p$. Use continuous \'etale
cohomology for the arithmetic target.

\begin{prop}\label{dyad25:arith}
For every supersingular abelian variety $A/k$ and every
$\ell\ne p$, restriction induces a natural isomorphism
\[
 \operatorname{coker}\bigl(\mathrm{CH}^c(A)\otimes\Z_\ell
       \longrightarrow H^{2c}(A,\Z_\ell(c))\bigr)
             \xrightarrow{\ \sim\ }D^c_\ell(A/k)
\]
in each codimension. Both groups are finite.
\end{prop}
\begin{proof}
This is a special case of the strong coniveau method of
Scavia and Suzuki \cite[Proposition~5.6]{dyad25:ss}.
We give a direct argument identifying generators of the
kernel of restriction. Codimension zero is immediate.
For $c\ge1$ set $V_c=H^{2c-1}(\bar A,\Z_\ell(c))$.
The Hochschild--Serre sequence over a finite field is
\[
 0\longrightarrow H^1(k,V_c)\longrightarrow H^{2c}(A,\Z_\ell(c))
 \longrightarrow H^{2c}(\bar A,\Z_\ell(c))^{G_k}\longrightarrow0.
\]
One may first use finite coefficients and then pass to the
limit by finiteness. The left group is finite, since it
is the group of coinvariants and the weight of $V_c$ is
$-1$.

Choose a finite extension $L/k$ over which Frobenius on
first cohomology is scalar. This is possible by
supersingularity and semisimplicity. Over $L$ every
geometric class of degree two twisted by one is a divisor
class with $\Z_\ell$ coefficients. The exterior algebra
description now gives a surjection of $G_L$-modules from
a finite direct sum of copies of $V_1$ onto $V_c$ by cup
product with products of $c-1$ such divisor classes.
Passing to coinvariants preserves surjectivity.

Over $L$, the image of $H^1(L,V_1)$ in arithmetic degree
two consists of torsion classes, hence of divisor classes.
Indeed, the Kummer sequence identifies the quotient by
$\operatorname{Pic}(A_L)\otimes\Z_\ell$ with the torsion-free
Tate module of the Brauer group, using finite generation
of $\operatorname{Pic}(A_L)$. Compatibility of
Hochschild--Serre with cup products gives algebraicity of
the entire image of $H^1(L,V_c)$ over $L$. Corestriction
to $H^1(k,V_c)$ is surjective. For a generator $F$ of $G_k$
and $d=[L:k]$ it is the quotient map
$V_c/(F^d-1)V_c\to V_c/(F-1)V_c$, by evaluation of
cocycles on $F^d$ and $F$, respectively. Thus pushforward
of these products realizes the entire kernel over $k$.
Finally every geometric invariant becomes algebraic over
$L$, so $d$ annihilates the cokernel by transfer.
\end{proof}

In codimension two the group can be recognized without
taking a quotient by a divisible subgroup. Here
$H^3_{\rm nr}$ denotes the subgroup in the cohomology
of the function field unramified at all codimension-one
points of the smooth proper model.

\begin{cor}\label{dyad25:nr}
For every supersingular abelian variety $A/k$ over a finite
field and $\ell\ne p$ one has
\[
 H^3_{\rm nr}(k(A)/k,\Q_\ell/\Z_\ell(2))
 \simeq D^2_\ell(A/k).
\]
In particular, if $F^2=-q$ and $q\equiv3\pmod4$, the
group at two has dimension over $\mathbb F_2$ equal to
\[
   \binom u4\,\#\bigl(\{-1,1\}\setminus J_p\bigr).
\]
For $p\equiv3\pmod8$ it is either zero or of dimension
$2\binom u4$. For any isotypic supersingular $A$ over $k$
the group vanishes at every odd $\ell\ne p$.
\end{cor}
\begin{proof}
An abelian variety belongs to the class $B(k)$ of
\cite[Definition~3.13]{dyad25:ctk}. The argument over $L$
in Proposition~\ref{dyad25:arith} gives the rational Tate
conjecture in every codimension over $k$. Thus $A$ belongs
to $B_{\rm Tate}(k)$ by
\cite[Proposition~3.15(d)]{dyad25:ctk}, so its third
unramified group with coefficients $\Q/\Z(2)$ is finite
by \cite[Theorem~3.18(c)]{dyad25:ctk}. Its $\ell$-primary
part therefore has zero divisible subgroup. By
\cite[Theorem~2.2]{dyad25:ctk} it is the torsion subgroup
of the arithmetic cycle cokernel. Apply
Proposition~\ref{dyad25:arith}, the count in
Proposition~\ref{dyad25:exact} and
Theorem~\ref{arb24jac:main}.
\end{proof}

\subsection{Products with two distinct orders}
The orbit argument also works in a mixed case. Suppose $q$
is odd and $q\equiv1\pmod4$. Consider a product $B\times C$
of abelian varieties over $k=\mathbb F_q$ satisfying
$F_B^2=q$ and $F_C^2=-q$ on first cohomology.

\begin{prop}\label{dyad25:mix}
For $B\times C$ integral Tate surjectivity at two holds in
every codimension on every power over every finite extension.
\end{prop}
\begin{proof}
Powers preserve the hypotheses. Over an even extension,
the new Frobenius has square equal to the new cardinality
on the whole space, so Theorem~\ref{arb24:main} applies.
An odd extension preserves the two hypotheses.

Use the bases in Lemma~\ref{arb24:split}, extending coefficients
as necessary. On $C$ only two-entry blocks occur, since
$-q\equiv3\pmod4$. Every complete block on $C$ is an
invariant divisor after twisting. A monomial of twisted
degree $2c$ using an odd number of entries from $C$ has
Frobenius square $-1$ and cannot contribute to an invariant.
For an even number of entries from each factor, the whole
monomial is algebraic over $k_2$ by pairing entries within
each factor. If any block is partially occupied, the orbit
of underlying sets has two members, and the invariant line
is generated by a transfer as before. Otherwise the $C$-part
is a product of invariant divisors. The remaining $B$-part
must itself be invariant and is algebraic by
Theorem~\ref{arb24:main}. Faithful flatness concludes the
proof.
\end{proof}

Here is a consequence which allows different isogeny
classes over the ground field.

\begin{cor}\label{dyad25:ellprod}
Let $A$ be a product of supersingular elliptic curves
over a finite field $k$ of square cardinality. In every
codimension on every power over every finite extension,
both integral cycle maps are surjective at every prime
$\ell\ne\operatorname{char} k$. In particular the third
unramified group with coefficients $\Q_\ell/\Z_\ell(2)$
vanishes.
\end{cor}
\begin{proof}
For each elliptic factor the normalized Frobenius root
$\zeta$ satisfies $\zeta+\zeta^{-1}\in\Q$, since the
cardinality is a square. This sum is an algebraic integer
of absolute value at most two, so the orders are among
$1,2,3,4,6$. No odd prime square divides them. At odd
primes the assertion on geometric invariants follows from
Theorem~\ref{st23:main}. In odd characteristic, after a
cubic extension all orders divide four and each elliptic
factor has Frobenius square either plus or minus the new
cardinality. Apply Proposition~\ref{dyad25:mix} and descend
by divided trace at two. The argument applies after any
initial finite extension. Proposition~\ref{dyad25:arith}
and Corollary~\ref{dyad25:nr} give the other assertions.
\end{proof}

For a nonsquare ground field, the same result holds for
products of supersingular elliptic curves at every odd
coefficient prime different from the characteristic, by
quadratic extension and divided trace. At two in odd
characteristic, write $a$ for the trace of an elliptic
factor. Then $a^2/q=(\zeta+\zeta^{-1})^2$ is a rational
algebraic integer in $[0,4]$. If nonzero, its $p$-adic
valuation is odd since $q$ is nonsquare, so it must be
three with $p=3$. Thus $\zeta^2+\zeta^{-2}$ is either
$-2$ or $1$, giving $\zeta^6=-1$ in both cases. Over a
cubic extension the product therefore has Frobenius
square equal to minus the new cardinality. For
$p\equiv1\pmod4$ Proposition~\ref{arb24jac:neg} applies,
and for $p\equiv3\pmod4$ condition (1) of
Theorem~\ref{dyad25:main} suffices by
Proposition~\ref{dyad25:exact}. In either case one
returns by divided trace. Conversely, uniform surjectivity
for all such products includes $E^4$ itself.

\begin{proof}[Completion of Theorem~\ref{dyad25:main}]
Proposition~\ref{dyad25:arith} gives the comparison of
targets. Taking $A=E^4$ and $\ell=2$ in
Corollary~\ref{dyad25:nr} proves the equivalence of (1)
and (3). The last assertion follows from
Corollary~\ref{dyad25:ellprod}.
\end{proof}

\section{Pairings for integral lattices with two weights}\label{pair25:sec}
The preceding discriminant bound can lose information when two
opposite eigenlines coalesce in the residue field. A triangular
basis gives an integral argument in this case. For CM elliptic
curves Rudd \cite[\S5]{pair25:rudd} already gives the leading-word
and ballot proof of integral generation in every degree, with
unequal conductors allowed. We use that method after a Smith
decomposition of an arbitrary lattice with two rational weights.
The Hodge calculation records the comparison with that antecedent.
Our application concerns the finite ground field and its extensions. The calculation
uses no assertion on rational Hodge classes of higher-dimensional
CM types or on general one-cycles. We work first over a discrete
valuation ring $R$ with fraction field $K$, uniformizer $\pi$
and residue field $\kappa$.

\subsection{A basis adapted to unequal elementary divisors}
Suppose a free lattice $T$ satisfies $T_K=U\oplus V$, with
both summands of the same dimension. Give them weights $+1,-1$.
The integral weight-zero part of an exterior power means its
intersection with the weight-zero space over $K$.

\begin{lem}[Two rational summands]\label{pair25:planes}
There is a decomposition into planes with bases $x_i,y_i$
such that $U$ has basis $x_i$ and $V$ has basis
$y_i+s_i x_i$, where $s_i=\pi^{-h_i}$ for an integer
$h_i>0$ or $s_i=0$ for $h_i=0$.
\end{lem}
\begin{proof}
The primitive sublattice $T\cap U$ admits a complement.
In bases of the two lattices $V$ is the graph of a matrix over
$K$ from the second summand to the first. Clear denominators,
apply Smith normal form and divide back. Absorb each integral
diagonal entry into the choice of lift in $T$. Absorb units
in the first basis and order by nonincreasing $h_i$.
\end{proof}

The integral issue is whether the opposite pairs generate before passage to the fraction field.

\begin{thm}[Integral generation by opposite pairs]\label{pair25:ballot}
The integral weight-zero algebra in $\bigwedge T$ is generated
in degree two. The statement includes residue characteristic two.
\end{thm}
\begin{proof}
Decompose by the exterior degree in each plane. Degree two in
a plane contributes its volume, already invariant. The remaining
nonempty positions have degree one. There must be an even number
$n=2m$ of such positions. Their tensor product has weight-zero
rank $\binom{n}{m}$ over $K$. We construct this many independent
reductions of pair products in the ambient tensor space.

For positions $i<j$ use juxtaposition in site order. The two
rational invariants are
\[
     P_{ij}=x_i y_j+s_jx_ix_j,\qquad
     Q_{ij}=y_i x_j+s_ix_ix_j .
\]
When $h_i>0$, take $Q_{ij}/s_i$ and
$P_{ij}-(s_j/s_i)Q_{ij}$. Both are integral. Their reductions
are $xx$ and $xy$ for $h_i>h_j$, and $xx$ and $xy-yx$ for
$h_i=h_j>0$. When $h_i=h_j=0$ use $xy,yx$ themselves.
The lexicographic order with $x$ first makes $xy$ the first
word of $xy-yx$ also in characteristic two.

Let $k_+$ count the positive heights and write $z=n-k_+$.
In the first $k_+$ positions choose a word in which every
prefix has at least as many $x$ as $y$. Match each $y$ to
a preceding unused $x$. Let $s$ be the number of unmatched
$x$ after this procedure. Allow in the last $z$ positions any
word whose absolute excess of one letter over the other is
at most $s$. Pair opposite letters in this tail until only
one kind remains. Each remaining letter can be paired with
an unused earlier $x$, since the reductions give both $xx$
and $xy$ for a positive height followed by zero. Pair the
remaining earlier $x$'s among themselves. Their number is
even. The specified word is the first term of the resulting
product, up to a unit from the site permutation. Distinct
first terms give independent reductions.

For clarity, fix a tail of absolute excess $a$. A ballot
prefix with $t$ letters $y$ exists with final excess at least
$a$ only for $0\le t\le(k_+-a)/2$. Its count is
$\binom{k_+}t-\binom{k_+}{t-1}$, by interchanging the letters
through the first negative step in each rejected prefix.
Here $k_+$ and $a$ have equal parity. The sum telescopes to
$\binom{k_+}{(k_+-a)/2}$, interpreted as zero if $a>k_+$.
This is exactly the number of unrestricted prefixes which
balance the specified tail, by binomial symmetry. Summing
over tails gives $\binom{n}{m}$. The weight-zero lattice
is saturated in the ambient free module. The reductions
therefore form a basis modulo $\pi$ in that lattice, and
Nakayama's lemma finishes the proof.
\end{proof}

\subsection{Frobenius weights and Hodge types}
We include the field argument, since grouping isogeny factors
incorrectly can introduce extra integral classes.
\begin{proof}[Proof of Theorem~\ref{pair25:main}]
Write $q=p^f$. In the finite-field case choose a root
$\alpha_j$ for each ordinary curve. Its two roots generate
an imaginary quadratic field $K_j$ in which $p$ splits.
Indeed the two valuations at $p$ are zero and $f$ in the
normalization $v(p)=1$, since the trace is a $p$-adic unit.
For the compositum of the $K_j$, let $\chi_j$ denote the
quadratic character cutting out $K_j$. Fix one place above $p$.
As the place is translated by an automorphism $\sigma$, the
valuation of $\alpha_j^2/q$ is $\pm f\chi_j(\sigma)$ with a
fixed choice of sign per $j$. Distinct characters are linearly
independent by orthogonality. Thus a product of integral powers
of the $\alpha_j/\sqrt q$ can be torsion only if every exponent
is zero. Squaring first eliminates the choice of square root.
This argument is unchanged by any finite extension.

On first cohomology of each block the two rational eigenspaces
after coefficient extension have equal dimension. The integral
lattice need not be the sum of the two eigenlattices. It is
the direct sum across the given factors, a property preserved
on taking powers. Independence shows that in twisted even degree
the fixed subspace is exactly the subspace balanced separately
in each block. In each multidegree its integral lattice is the
tensor product of the balanced lattices. Indeed each such
intersection is saturated and hence a direct summand over $R$,
so the product is saturated and has the correct rational span.
Theorem~\ref{pair25:ballot} applies separately to each block.
Every degree-two invariant is algebraic over the field under
consideration by Section~\ref{nr22:sec}. Faithfully flat descent
of the image of divisor products proves the first assertion.

Over $\C$ use the action of each imaginary quadratic field
transported through a rational isogeny. Over the compositum
the two first-cohomology spaces of a block are precisely the
two eigenspaces, one holomorphic and one antiholomorphic. A
rational Hodge class has zero total imbalance. All Galois
conjugates of each of its nonzero weight components also occur,
so if the individual imbalances are $a_j$, then
$\sum_j a_j\chi_j(\sigma)=0$ for every $\sigma$. Orthogonality
again forces every imbalance to vanish. Conversely the separately
balanced subspace is Galois stable and consists entirely of
classes of type $(c,c)$ in degree $2c$. It is therefore the
scalar extension of the rational Hodge space. After completion
and finite coefficient extension, the integral Hodge lattice
is its intersection with integral cohomology, since the original
intersection was primitive. Apply Theorem~\ref{pair25:ballot}
at every prime and the integral Lefschetz theorem on $(1,1)$
classes. The quotient by divisor products is finitely generated
and has zero completion at every prime. It is zero.
\end{proof}

The following consequence allows arbitrary twists and any
number of ordinary and supersingular elliptic curves at once.
For $X$ over $k$ write $X_d=X_{k_d}$.

\begin{cor}[An absolute multiplier for products of elliptic curves]\label{pair25:twelve}
Let $X$ be a product of abelian varieties, each $k$-isogenous
to a power of some elliptic curve over $k$. In particular $X$
may be any product of elliptic curves. Uniformly in $q$, the
number of factors, the codimension, $n,d\ge1$ and $\ell\ne p$,
\[
                         12D_\ell^c(X_d^n/k_d)=0.
\]
Thus integral surjectivity holds for every $\ell\ge5$ away from
the characteristic. For purely ordinary factors the multiplier
can be replaced by the least common multiple of the orders of
the ratios of consistently chosen roots within each quadratic
field, with the empty least common multiple equal to one.
\end{cor}
\begin{proof}
Work over the current finite field, still denoting its size by
$q$. In each ordinary quadratic field choose the root with
valuation zero at one specified place above $p$. The ratio
of any two chosen roots in that field is a unit at both places
above $p$ and at all other finite places, and has complex absolute
value one. Its order divides $4$ or $6$ by the roots of unity
in imaginary quadratic fields. Passing to the stated least
common multiple makes all these roots agree within each field.
Tate's isogeny theorem then puts the product of all blocks in
that field in a single ordinary isogeny class of powers.
Theorem~\ref{pair25:main} applies. Trace gives the asserted
multiplier in the ordinary case.

For the mixed case pass to degree $12$ if $p$ is odd and
degree $24$ if $p=2$. Over this extension all supersingular
elliptic roots are the same positive scalar. To see this
directly, a supersingular trace $t$ satisfies
$v_p(t)\ge f/2$ for $q=p^f$ and $|t|\le2\sqrt q$.
If $f$ is even the normalized trace is $0,\pm1,\pm2$.
For $f$ odd it is zero or, at $p=2,3$, it may be
$\pm\sqrt p$. The normalized roots thus have orders dividing
$12$ except possibly order $8$ at $p=2$.
The same scalar assertion holds for each corresponding
isogeny block by semisimplicity.

The ordinary character calculation forces balance in every
ordinary block, even with the scalar slots present. The
remaining scalar block has even degree and every twisted
basis wedge there is a product of invariant pairs. Integral
K\"unneth and saturation as above prove surjectivity over
this extension by divisor products. Trace to the current field
multiplies each original class by the extension degree.
When $p=2$, the extra factor two is a coefficient unit.
This proves the bound in all cases.
\end{proof}

For all the supersingular blocks allowed in the corollary,
let $D$ be the ordinary least common multiple above. The mixed
bound can then be replaced by $\operatorname{lcm}(D,2)$,
or by $D$ if the field has square cardinality. Indeed over the
indicated extension the ordinary character argument forces all
ordinary blocks to balance, since supersingular values have
finite order. The remaining invariant lattice on the supersingular
product is algebraic by the proof of Corollary~\ref{dyad25:ellprod}.
Indeed every isogeny block has the same roots as its elliptic
factor, up to multiplicity. Over a square field and at odd
primes Theorem~\ref{st23:main} applies. At two after a cubic
extension, semisimplicity gives the identities $F^2=q'$ or
$F^2=-q'$ on the full lattices of the respective blocks for
the new size $q'$. Apply Proposition~\ref{dyad25:mix} and
return by odd trace.
Tensor the cycles and use trace. In particular, over a square
field one may add any product of supersingular elliptic curves
to the finite-field part of Theorem~\ref{pair25:main} while
retaining integral surjectivity. This last assertion allows
cycles beyond divisor products.

The multiplier does not give a nonzero obstruction at two or
three. Even the need for either prime in a particular example
requires a separate argument. The use of an actual product
between different rational blocks is essential to the proof.
An isogeny mixing them can glue their integral lattices.

\section{Quadratic covers and integral Frobenius orbits}\label{dyad26:sec}
The two residual classes of Theorem~\ref{dyad25:main} can be
obtained together by working first on a curve with many
degree-one character spaces. The covering group will have
order prime to the coefficient prime. The key calculation
is the Gysin map for one component of a degenerate fiber.
For the wider theory of quadratic sheaves and their
Frobenius eigenvalues see Takeuchi \cite{dyad26:takeuchi}.
Here we need a specified geometric cycle giving an integral
generator even at two, over its prescribed field. We first
treat individual characters and then allow Frobenius to
permute the factors.

\subsection{A primitive class on an affine cover}
Let $k=\mathbb F_q$ have odd characteristic $p$. Fix a
prime $\ell\ne p$ and let $W$ be the ring of integers of a
finite extension of $\Q_\ell$ containing $\mu_p$. Fix a
nontrivial character $\psi:\mathbb F_p\to W^\times$.
A subscript $\psi$ denotes projection to the corresponding
character by the idempotent
$p^{-1}\sum_{t\in\mathbb F_p}\psi(-t)[t]$ for translation
by $t$. All cohomology in this construction is geometric,
with coefficients in $W$. The idempotent is integral and
kills a trivial representation even when $\ell=2$.

For a nondegenerate quadratic form $Q$ in $2b>0$ variables
over $k$ set
\[
             Y_Q=\{(x,z):z^p-z=Q(x)\}.
\]
Translation acts on $z$. For a finite field $L$ of odd
characteristic write $\eta_L$ for the quadratic character
of $L^\times$.

\begin{lem}[One component of the special fiber]\label{dyad26:gysin}
If $Q$ is hyperbolic, write $Q=u\cdot v$ with $u,v$ of
length $b$. Then $H^{2b}(Y_Q,W(b))_\psi$ is free of rank
one and is generated by the projection of the class
\[
                         v=0,\qquad z=0 .
\]
Every other cohomological degree has zero $\psi$-part.
\end{lem}
\begin{proof}
On the open set $v\ne0$, projection to $v$ is a Zariski
locally trivial affine-space bundle of rank $b$. Indeed
where $v_i\ne0$ we solve for $u_i$, leaving $z$ and the
other $u$ coordinates free. Pullback from the base is an
isomorphism on cohomology by homotopy invariance, hence
the translations act trivially there. The complement is
the disjoint union of $p$ copies of affine $b$-space
indexed by $z\in\mathbb F_p$. Both the cover and this
closed subscheme are smooth, the immersion of codimension
$b$. Apply the Gysin sequence \cite[\S16]{MilneInt8}
and the exact character projector. In degree $2b$ with
twist $b$ this identifies the character part with that of
the degree-zero cohomology of the closed subscheme by the
Gysin map. In the regular module the projection of the
basis vector at zero generates the character line since
$p$ is a unit. All assertions can first be made at each
finite coefficient level and then passed to the limit.
\end{proof}

For $a\in k^\times$ let $C_a$ be the smooth projective
model of the affine curve $C_a^\circ$ given by
$y^p-y=ax^2$. Its hyperelliptic presentation
$x^2=(y^p-y)/a$ shows that it has one rational point
at infinity. Let $V_a=H^1(C_a,W)_\psi$ for translation
of $y$. We give the elementary normalization of this
quadratic Gauss line to keep track of its sign.

\begin{lem}[Two choices of Frobenius]\label{dyad26:gauss}
The module $V_a$ is free of rank one. The eigenvalue
$\alpha_a$ of geometric Frobenius on it satisfies
\[
      \alpha_a=\eta_k(a)\alpha_1,\qquad
      \alpha_1^2=\eta_k(-1)q.
\]
For a nondegenerate $Q$ of dimension $2b$ the twisted
line $H^{2b}(Y_Q,W(b))_\psi$ has eigenvalue
$\eta_k((-1)^b\det Q)$, where the determinant is taken
in the symmetric matrix convention $Q(x)=x^t Bx$.
In particular the line is fixed exactly when $Q$ is
hyperbolic.
\end{lem}
\begin{proof}
On the curve the nontrivial character part is unchanged
on deleting infinity, by localization. It is concentrated
in degree one and free, by the integral cohomology of a
smooth projective curve. For $Q=\sum_{i=1}^m a_i x_i^2$
the map
\[
       \prod_i C_{a_i}^{\circ}\longrightarrow Y_Q,\qquad
            (x_i,y_i)_i\longmapsto ((x_i)_i,\textstyle\sum_i y_i)
\]
is finite \'etale with group the kernel of summation on
$\mathbb F_p^m$, as follows fiberwise from the translation
torsors over affine $m$-space. Its degree is $p^{m-1}$.
Pullback thus identifies the $\psi$-part on the right
with the simultaneous $(\psi,\ldots,\psi)$-part on the
left by transfer. K\"unneth identifies the latter with
$\bigotimes_i V_{a_i}$ in degree $m$. In particular for
the split binary form with entries $a,-a$,
Lemma~\ref{dyad26:gysin} shows that the two ranks multiply
to one and that $\alpha_a\alpha_{-a}=q$.

Scaling $x$ over the quadratic extension identifies $C_a$
with $C_1$. For nonsquare $a$ its conjugate identification
differs by the hyperelliptic involution, which acts by
$-1$ on first cohomology. Indeed the sum of a point and its
involute is linearly equivalent to twice infinity, and this
gives inversion on the Jacobian. These identifications
commute with translation of $y$. This proves both formulas
for $\alpha_a$. Diagonalizing $Q$ over $k$ and multiplying
the eigenvalues now gives the last formula. To recall the
split criterion, every nondegenerate form of dimension
at least three over a finite field of odd order is isotropic:
in a diagonal ternary subform the two sets
$\{a x^2\}$ and $\{-c-b y^2\}$ each have $(q+1)/2$
elements and intersect. Splitting off hyperbolic planes
therefore reduces the criterion to the binary case.
\end{proof}

\subsection{The two missing monomials}
Consider $p\equiv3\pmod4$, the curve $E$ of
Theorem~\ref{dyad25:main} and $k=\mathbb F_p$.
Extend the unramified coefficient ring of
Section~\ref{dyad25:sec} to contain $\mu_p$. This is
still an unramified extension since $p$ is odd.

\begin{prop}[The pure fourth powers]\label{dyad26:four}
Both $z_1$ and $z_{-1}$ in Section~\ref{dyad25:sec}
are algebraic over $\mathbb F_p$. Consequently $J_p=\Z$.
\end{prop}
\begin{proof}
For either sign choose $a$ so that $\alpha_a$ equals the
chosen Frobenius root on $H^1(E,W)$. Both choices are
available by Lemma~\ref{dyad26:gauss}. The form
$Q=a\sum_{i=1}^4 x_i^2$ is hyperbolic. Concretely, take
$h,j\in\mathbb F_p$ with $h^2+j^2=-1$. A plane on which
$Q$ vanishes is the graph of the matrix
$\left(\begin{smallmatrix}h&j\\-j&h\end{smallmatrix}\right)$.
Its negative graph is a complementary isotropic plane,
so the first plane can be used as $v=0$.
In $(C_a^\circ)^4$ impose membership of $(x_i)_i$ in
this plane and $\sum_i y_i=0$. Take its closure as a
cycle in $C_a^4$ and project to the four indicated
characters. The translations and the plane are defined
over the ground field. By Lemma~\ref{dyad26:gysin} and
the finite \'etale pullback in Lemma~\ref{dyad26:gauss}
this gives a generator of $V_a^{\otimes4}(2)$ integrally.
Restriction to the affine product is an isomorphism on
these character spaces by K\"unneth, so the calculation
does not require an intersection at infinity.

Send a generator of $V_a$ to $e_+$ or $e_-$ according
to the root chosen, killing the complementary characters.
This is an integral equivariant map on degree one.
The integral homomorphism theorem of Tate \cite{fer21:tate}
realizes it by a divisor correspondence from $C_a$ to $E$
with $W$ coefficients, using the Jacobian and the Poincar\'e
class as in Proposition~\ref{fer21:descent}. Four exterior
copies send the constructed cycle class to a unit times
the required $z_j$. Divide by this unit. Faithful flatness
returns to the original coefficients, and
Proposition~\ref{dyad25:exact} gives $J_p=\Z$.
\end{proof}

\subsection{Quadratic forms on restrictions of scalars}
For the extension beyond a fourth power it matters that
the preceding construction need not use the same curve
in every position. We also allow the positions to be
permuted by Frobenius. Let $L_i/k$ be finite extensions
of degrees $h_i$, with repetitions allowed, and let
$a_i\in L_i^\times$. Write $N=\sum_i h_i=2b>0$ and put
\[
 T=\prod_i\operatorname{Res}_{L_i/k} C_{a_i},\qquad
 Q((x_i)_i)=\sum_i\operatorname{Tr}_{L_i/k}(a_i x_i^2).
\]
Here $C_{a_i}$ is now defined over $L_i$. The form is
nondegenerate by separability. After base change to $\bar k$,
$T$ is a product with one curve per embedding of each $L_i$.
Projecting to $\psi$ in every position gives a line
$U\subset H^N(T,W(b))$.

\begin{lem}[A generator over the field of the orbit]\label{dyad26:weil}
The line $U$ has Frobenius scalar
\[
              q^{-b}\prod_i(-1)^{h_i-1}\alpha_{a_i,L_i},
\]
where the eigenvalue in each factor is that for $L_i$.
If this scalar is one, a generator of $U$ is the class of
a cycle on $T$ over $k$ with coefficients in $W$.
\end{lem}
\begin{proof}
For a cyclically permuted family of $h_i$ lines, the product
of the transition scalars is the eigenvalue of $F^{h_i}$
on its first line. The sign of the cycle is required because
the factors have degree one. This gives the stated formula.

On the open product of the affine curves map to $Y_Q$ by
retaining the $x$ coordinates and setting
$z=\sum_i\operatorname{Tr}_{L_i/k}(y_i)$. After splitting
all the fields this is the finite \'etale cover used in
Lemma~\ref{dyad26:gauss}. The induced identification of the
character lines therefore commutes with Frobenius over $k$.
If the scalar is one, that lemma says that $Q$ is hyperbolic
over $k$. Pull back the component in Lemma~\ref{dyad26:gysin}
and take its closure in $T$. The product character projector
on the geometric factors is defined over $k$ as a
correspondence. Indeed, in the product of translation
graphs the conjugation action permutes the indices and
preserves their coefficients. Each orbit sum of geometric
cycles descends as a cycle over the perfect field $k$,
since the distinct geometric components of an integral
closed subvariety have multiplicity one after separable
extension. This uses actual cycles, as in
Lemma~\ref{nr22:norm}. Applying that correspondence yields
a class in $U$ which restricts to a generator on the open
product. The restriction on the projected part is an
isomorphism by the curve calculation. In particular no
division by any $h_i$ has occurred.
\end{proof}

\subsection{A monomial criterion}
The same construction transports an entire orbit of lines
at once. Say that a first cohomology lattice over $W$
has a monomial basis if geometric Frobenius $F$ takes each
basis vector to a unit times another basis vector. For an
orbit of length $h$ on the lines, write $\beta$ for the
scalar of $F^h$ on any one of them. As before $k_h$ is
the degree-$h$ extension of $k$.

\begin{thm}[Quadratic characters on the orbits]\label{dyad26:mono}
Let $A/k$ be an abelian variety. Suppose $H^1(\bar A,W)$
has a monomial basis and each orbit satisfies
\[
                    \beta^2=\eta_{k_h}(-1)q^h .
\]
Then $D^c_\ell(A^n_{k_d}/k_d)=0$ for all $c,n,d$ with
$n,d\ge1$.
\end{thm}
\begin{proof}
The condition persists on direct sums and under finite
extension of the ground field. Indeed for $F^d$ the length
is $h/g$ and the new scalar is $\beta^{d/g}$, where
$g=\gcd(h,d)$. The quadratic character of $-1$ is raised
to the power $d/g$ on passing from $k_h$ to $k_{dh/g}$.
Thus we may work with $A$ over the current field.

In $\bigwedge^{2b}H^1(\bar A,W)(b)$ take the orbit of a
basis wedge $w$ with its twist, first considering just
its underlying set of indices. Assume $b>0$ since degree
zero is immediate. If the orbit has length $e$ and
$F^e w\ne w$, its span has no invariants by torsion-freeness.
Otherwise the invariants have basis
$\sum_{j=0}^{e-1} F^jw$. It suffices to realize $w$ over
$k_e$ and take trace. Rename this field $k$. The indices
of $w$ are now a union of entire orbits of lengths $h_i$,
and the scalar on the twisted wedge is one.

For a representative $v_i$ of each orbit, set $L_i=k_{h_i}$
and choose $a_i\in L_i^\times$ so that
$\alpha_{a_i,L_i}=\beta_i$, possible by
Lemma~\ref{dyad26:gauss}. The scalar in
Lemma~\ref{dyad26:weil} is exactly that on $w$, with the
same permutation signs. Obtain the cycle there on $T$.
Over $L_i$ the map on first cohomology taking a generator
of $V_{a_i}$ to $v_i$ and zero on its complementary
character spaces commutes with $F^{h_i}$. Realize this
map by a divisor on $C_{a_i}\times A_{L_i}$ with $W$
coefficients as in Proposition~\ref{dyad26:four}. Here
a map $H^1(C_{a_i})\to H^1(\bar A)$ corresponds by duality
on the curve to the degree-$(1,1)$ part of a divisor
class. The integral realization follows also by applying
Tate's homomorphism theorem to $A$ and the Jacobian
and pulling back the normalized Poincar\'e class.

Choose actual representatives of these divisors and take
the exterior product of all their conjugates, one per
embedding in every family. This product descends by
the same orbit-sum argument as in Lemma~\ref{dyad26:weil}.
It defines a codimension-$N$ correspondence from $T$ to
$\prod_i\operatorname{Res}_{L_i/k} A_{L_i}$, with $N=2b$.
On the projected generator its image is the exterior
product of the conjugate vectors up to a unit. Pulling back
along the diagonal from $A$ cups these vectors in the
given order. They are distinct basis entries up to units,
so the result is a unit times $w$. There is no summation
over orderings. Dividing by the unit and taking the trace
described above realizes every invariant over $W$.
Flat base change commutes with the kernel of $F-1$
and the image of the cycle map. Faithful flatness over
$\Z_\ell$ proves the assertion.
\end{proof}

At two there is a useful consequence of the sign condition.
Suppose that $A$ is supersingular and the basis is monomial
after an odd degree extension over an unramified coefficient
ring. Then the conclusion holds at two. Indeed enlarge
the unramified ring to include $\mu_p$ and make a further
odd degree extension to remove the odd parts of all
normalized eigenvalue orders. With $q$ denoting the new
cardinality, $\beta^2/q^h$ is a root of unity of $2$-power
order in the unramified ring. It is $1$ or $-1$, since
adjoining a square root of $-1$ is ramified at two.
Reduction modulo two gives $\beta=1$ there, hence
$\beta^2\equiv1\bmod4$. This singles out precisely the
sign $\eta_{k_h}(-1)$. Apply Theorem~\ref{dyad26:mono}
over this extension and all further extensions. Over any
initial field of definition take the compositum with the
chosen odd degree extension and return by divided trace.

\subsection{Consequences for supersingular and ordinary factors}
We first use the criterion at two and then combine it
with the results for odd primes.

\begin{proof}[Proof of Theorem~\ref{dyad26:main}]
Proposition~\ref{dyad26:four} and
Proposition~\ref{dyad25:exact} give the first equality.
For the general assertion at two remove all odd parts of
the normalized orders by a common odd degree extension.
In each isotypic factor the normalized eigenvalues now
either all have order at most two or all have the same
order $2^r$ with $r\ge2$. Indeed the original eigenvalues
are conjugate, and conjugation changes the chosen square
root of the cardinality at most by a sign.

On a factor of the first kind we have $F^2=q$ by
semisimplicity, and for $r=2$ we have $F^2=-q$.
In both cases Lemma~\ref{arb24:split}, applied with
$q$ or $-q$, gives a monomial basis after unramified
extension of the coefficients. For $r\ge3$ put
$h=2^{r-1}$. Then $F^h=-q^{h/2}$. The polynomial
$(1+X)^h+q^{h/2}$ is Eisenstein at two. As in
Proposition~\ref{arb24jac:neg} the first cohomology
lattice is free over the resulting discrete valuation
ring, giving integral blocks $v,Fv,\ldots,F^{h-1}v$.
The direct sum of all these bases is monomial. The
consequence of Theorem~\ref{dyad26:mono} just proved
therefore applies to the full product.

For an isotypic supersingular factor at any odd
$\ell\ne p$ use Theorem~\ref{arb24jac:main}. For a
product of supersingular elliptic curves at such a prime
use Corollary~\ref{dyad25:ellprod} after passing to the
quadratic extension, then divide the trace by two. This
last argument also works for products of factors each
isogenous over the given field to a power of a supersingular
elliptic curve, by the argument following
Corollary~\ref{pair25:twelve}. These odd-prime arguments
include characteristic two. Finally
Proposition~\ref{dyad25:arith} identifies the arithmetic
cokernel with the geometric one throughout.
\end{proof}

By Corollary~\ref{dyad25:nr}, the third unramified
cohomology group with coefficients $\Q_\ell/\Z_\ell(2)$
vanishes in each of the cases and at the primes covered
by Theorem~\ref{dyad26:main}, including all the indicated
powers and extensions.

\begin{cor}[The cost of ordinary twists]\label{dyad26:ordinary}
Let $X=A\times B$, with $A$ a product of factors each
isogenous over $k$ to a power of an ordinary elliptic curve
and $B$ a product of factors each isogenous over $k$ to a
power of a supersingular elliptic curve. Let $D$ be the
least common multiple of the orders of the ordinary root
ratios in Corollary~\ref{pair25:twelve}, taken to be one
if there are no ratios. For every $\ell\ne p$,
\[
                 D\,D^c_\ell(X^n_{k_d}/k_d)=0
                    \qquad (n,d\ge1).
\]
At two in odd characteristic one may take for $B$ any
product of isotypic supersingular abelian varieties. At
every invertible prime one may instead take for $B$ a
single isotypic supersingular abelian variety.
\end{cor}
\begin{proof}
Over $k_{dD}$ all consistently oriented ordinary roots
agree within each field. In the character argument of
Theorem~\ref{pair25:main} the supersingular roots divided
by the square root of the cardinality have zero valuations
at every place. Hence each ordinary field must still be
balanced separately. On the balanced part the ordinary
operator after twisting is the identity. The remaining
tensor is therefore an invariant of the supersingular
factor with its own twist. This description is integral:
in each K\"unneth component the tensor product of the
two invariant submodules is saturated, since each is the
kernel of an endomorphism of a free lattice over a discrete
valuation ring. The rational equality thus gives equality
of lattices. Use Theorem~\ref{pair25:main} on the ordinary
part and the proof of Theorem~\ref{dyad26:main} on the
supersingular part, take exterior products and apply trace.
\end{proof}

The last bound requires no extra factor of two for the
supersingular part over a nonsquare field. It does not
give a lower bound for the obstruction from ordinary twists.
The product assumption on the supersingular side supplies
the direct sum of integral bases. An isogeny between
different rational blocks need not preserve that property.

\subsection{A finite test for twists of order twice an odd number}
For many ordinary products there is a further reduction.
The unresolved part can be placed entirely in degree four.
Keep $X=A\times B$ as above, allowing $B$ to be any
product of isotypic supersingular abelian varieties, and
assume $p$ odd. Write $D$ for the ordinary multiplier,
and assume $4\nmid D$. Choose an odd integer $e$ divisible
by the odd parts of $D$ and of all normalized orders for
$B$. In particular $e=1$ works in the purely ordinary
case with only quadratic twists.

\begin{prop}[One test in codimension two]\label{dyad26:twists}
Under these assumptions the following conditions are equivalent.
\begin{enumerate}
\item $D^c_2(X^n_{k_d}/k_d)=0$ for every $n,d\ge1$ and every $c$.
\item $D^2_2(X^4_{k_e}/k_e)=0$.
\item On $X^4_{k_e}$ take two classes in
$H^2(\bar X^2,\Z_2(1))$ on the first and last pair of
copies respectively, each with $F^e$-eigenvalue $-1$.
Their exterior product is always algebraic over $k_e$.
\end{enumerate}
\end{prop}
\begin{proof}
The first condition implies the second, and the second
implies the third. Suppose the third holds. Work first
over $k_e$, writing $F,q$ for its geometric Frobenius and
size. We may enlarge coefficients to a finite extension
ring $W$ splitting the ordinary roots and containing the
unramified ring used for the supersingular bases. Taking
the $-1$ eigenspace commutes with this flat extension.
On any power of $X$ the product of two degree-two classes
of sign $-1$ is now algebraic. Indeed the degree-two
K\"unneth decomposition is stable termwise under $F$, so
each class is a sum of pullbacks of such classes from
$X^2$. Pull back the stated exterior products along the
coordinate maps to $X^4$, allowing repeated coordinates.

Group the ordinary factors by their quadratic field.
Within each group their oriented roots now coincide up to
sign. Both conjugate roots of each individual factor carry
the same relative sign. In a fixed multidegree by factors,
on the balanced part with its Tate twist, $F$ therefore
acts by a single sign. As in Corollary~\ref{dyad26:ordinary},
only these balanced parts can contribute. Their integral
lattices are spanned by products of degree-two classes each
having sign $1$ or $-1$. Indeed apply
Theorem~\ref{pair25:ballot} within each field, choosing
the elementary planes separately on each actual factor
and ordering all these planes by height. Each pair in that
proof uses a fixed multidegree and has the product of the
two relative signs. Invariant degree-two classes are
divisor classes over the ground field.

Take a product of these pairs of total sign $\delta$ and
a supersingular basis wedge with its twist. In each fixed
ordinary multidegree the invariants are spanned by the
products just described times the $\delta$-eigenspace of
the supersingular factor, since the balanced lattice is
free and $F$ acts there by $\delta$. Use the monomial
basis in the proof of Theorem~\ref{dyad26:main}. If the
underlying set of the supersingular wedge has orbit length
$f>1$, then $f$ is even. A contribution requires that
$F^f$ fix the wedge. The ordinary pairs are then also
fixed by $F^f$. Realize the wedge over $k_f$ relative to
the current field by Theorem~\ref{dyad26:main}, multiply
by the ordinary divisor classes there, and take trace.
This gives the required orbit generator even for
$\delta=-1$.

For a fixed underlying set, the supersingular wedge uses
whole blocks. Blocks of length $h\ge4$ have twisted
determinant $(-1)^{h-1}(-1)=1$ and are algebraic by
Theorem~\ref{dyad26:main}. A block of length two has
twisted determinant $1$ or $-1$. Pair the remaining
singletons arbitrarily, since they occur in even number.
Their roots all square to the same value
$\eta_k(-1)q$ for the current field $k$, by the unramified
sign calculation after Theorem~\ref{dyad26:mono}.
Thus each such pair also has sign $1$ or $-1$. Among
all degree-two factors, ordinary and supersingular
together, the negative ones occur in even number.
Their products two at a time are algebraic by the third
condition. This proves surjectivity over $k_e$ after
faithfully flat descent of coefficients.

Over every odd extension of $k_e$ the invariant spaces
are unchanged. Indeed the ordinary balance condition is
unchanged, and on the balanced part tensored with the
twisted even supersingular cohomology the operator has
order a power of two. Over even extensions of $k_e$ the
ordinary ratios are trivial and
Corollary~\ref{dyad26:ordinary} applies. Finally, for any
$k_d$ the extension from it to its compositum with $k_e$
has odd degree. Divided trace proves the first condition.
\end{proof}

This equivalence isolates the need to descend products of
two negative classes. Algebraicity of the individual
classes over a quadratic extension gives twice the product
by trace, which alone does not prove the third condition.
No assertion on these remaining products is required for
Theorem~\ref{dyad26:main}.

\section{Limitations and open problems}\label{s:open}
The prescribed ground field matters. An isogeny of degree
divisible by the coefficient prime need not preserve the
integral direct sum used in the proofs. All the coefficient
primes considered in the statements differ from the characteristic.

\paragraph{Question on ordinary twists.}
Under the assumptions of Proposition~\ref{dyad26:twists}, is
the exterior product of every two classes of sign $-1$ in
$H^2(\bar X^2,\mathbb Z_2(1))$ algebraic on $X^4$ over $k_e$?
The sign here refers to $F^e$. An answer in the affirmative
would give all the dyadic surjections in that proposition.
Passage to the quadratic extension followed by trace only
produces twice the desired class. This loss alone does not
establish a nonzero cokernel.

\paragraph{Question on isogenies.}
For which integral Frobenius lattices can the product hypothesis
on the supersingular factors of Theorem~\ref{dyad26:main} be
replaced by an isogeny to such a product of even degree while
retaining surjectivity at two on all powers?

\section{Code and reproducibility}\label{s:code}
Zenodo hosts the software and reference outputs
\cite{zen32b}. The persistent identifier is
\href{https://doi.org/10.5281/zenodo.25852265}{10.5281/zenodo.25852265}.
The file \path{programs.csv} maps each article to its programs.
The exterior algebra and plane computations are in \path{calculos/exterior} and \path{calculos/extension26}, respectively.

For an exterior-power check run
\path{python3 calculos/exterior/exterior22.py --cpu}.
For $m=7$ and $p=2$ there are thirty ordered triples with
nonzero entries of sum zero. Since $\langle 2\rangle$ has
index two and excludes $-1$, the signed orbit sum in
\eqref{fer21:condition} is measured by giving each entry in
$\{1,2,4\}$ weight one and every other entry weight minus one.
The program counts balanced subsets by exterior degree, first
allowing individual labels and then taking entire orbits.
With CUDA 12 on Windows, omit \path{--cpu} for an exhaustive
comparison using one bit per label. The two counts summed over
all degrees are $75\,138\,536$ and $128$. The comparison
checks the combinatorial condition of Lemma~\ref{nr22:odd}.
No arithmetic conclusion relies on this enumeration.

For the quadratic-cover checks see \path{calculos/extension26/planes26.py} and its JSON output. They are supplementary checks of the plane calculation. The cohomological descent is proved in the text.

\section*{Provenance and review}
ChatGPT and Codex assisted with mathematical development, literature searches, computation, writing and editing. The arguments are offered for independent review. No formal verification, complete human certification or assertion of priority is implied.

\end{document}